\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,lmodern}
\usepackage[T1]{fontenc}
\usepackage[a4paper,textwidth=148mm,textheight=240mm,centering]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Realization of Refinement Monoids and Classification of Regular Rings}}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\Cl}{\operatorname{Clop}}
\numberwithin{equation}{section}

\title[Refinement monoids and regular rings]{Realization of Refinement Monoids and Classification of Regular Rings}
\author{Luca Blanchi}
\date{December 30, 2026}
\thanks{Research manuscript. AI systems developed arguments and prepared the text under the author's direction. The manuscript has not undergone independent human mathematical review.}
\begin{document}
\begin{abstract}
We realize every countable conical tame refinement monoid as $V(R)$ for a countable von Neumann
regular algebra with local units over any countable field. We lift finite diagrams of projectives
along a sequence of finitely generated monoids. For regular monoids the construction works over
any field, answering Problem 8.2.3 of Ara, Bosa, Cantier, Pardo and Vilalta. We also prove a relative realization theorem for extensions with dimension monoid quotient.
One unital algebra realizes all nonzero pointed countable conical tame refinement monoids by central
quotients. For several classes of fixed monoids, including countable primely generated ones, we reduce
graph isomorphism to both ring isomorphism and Morita equivalence. Given a nonzero countable unital
regular algebra $T$ over a countable field, we obtain the same reductions among primitive extensions
with fixed centre, quotient $T$ and monoid $\{0\}\sqcup(\mathbb Q_{>0}\times V(T))$. Finally, the
general countable realization problem is equivalent to realizing a single prescribed monoid by a
primitive stably finite regular ring with a unique normalized rank.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

For a von Neumann regular ring \(R\), let \(V(R)\) denote the monoid of equivalence classes of
idempotents in finite matrices over \(R\), with addition given by block sum. This is a conical
refinement monoid. The realization problem asks which conical refinement monoids arise in this way. We
consider the countable case. Recall that refinement means that any two finite sums with the same value
are the row and column sums of a matrix over the monoid. Conicality means that a sum can be zero only
if all its terms are zero.

Ara and Goodearl \cite{AG} call a refinement monoid \emph{tame} if it is a direct limit of finitely
generated refinement monoids. Ara, Bosa and Pardo \cite[Theorem B]{ABP} settled the realization
problem for finitely generated conical refinement monoids. The work of Ara, Bosa, Cantier,
Pardo and Vilalta \cite{ABCPV} gives realizations for countable super adaptable monoids. We address
the passage from finitely generated monoids to general countable tame monoids. We describe homomorphisms between finite stages
in terms of their $I$-systems and, for regular monoids, obtain realization over arbitrary fields
(Corollary~\ref{regfield}). These results address Problems 8.2.2 and 8.2.3 of \cite{ABCPV}, respectively.

\par\noindent\textbf{Theorem A.}\ \itshape Let \(M\) be a countable conical tame refinement monoid and let \(k\) be a countable
field. There exists a countable von Neumann regular \(k\)-algebra \(R\) with local units and
\(V(R)\cong M\). If \(u\) is an order unit of \(M\), one may take \(R\) unital with \([R]\)
corresponding to \(u\).\par\normalfont

The difficulty with taking direct limits is that realization of the terms supplies no homomorphisms
inducing the connecting maps. We use a weaker lifting property. At any one stage choose finitely many
morphisms between projectives and finitely many equations they satisfy. We construct the next
realization so that the morphisms can be assigned images satisfying those equations. In particular we
may keep both equations defining an isomorphism. Repeating this construction preserves enough
morphisms to determine the monoid in the limit.

There is a second way to approximate a monoid. Suppose that $I$ is an order ideal of $M$ and that only
$M/I$ has a presentation by simplicial monoids. We can retain a given realization of $I$ throughout
the approximation. In this case relations in $M$ can identify distinct elements of $I$ after addition
of an element outside $I$. Thus even the map on group completions induced by inclusion of $I$ need not
be injective.

A dimension monoid is a direct limit of finite powers of $\mathbb N$, equivalently the positive cone
of a dimension group \cite{AG,EHS}. A regular category here is an additive category with split
idempotents in which every morphism has an inner inverse. Its monoid $V$ consists of object classes
under direct sum.

\par\noindent\textbf{Theorem B.}\ \itshape Let \(M\) be a countable conical refinement monoid with order ideal \(I\). Let \(k\) be a
countable algebraically closed field. Suppose \(I\) is cancellative and is realized by a countable
regular additive idempotent-complete \(k\)-linear category \(\mathcal D\). If \(M/I\) is a dimension
monoid, there is such a category realizing \(M\) and containing \(\mathcal D\) as a full subcategory
representing \(I\).\par\normalfont

In particular, if both \(I\) and \(M/I\) are dimension monoids, \(M\) is realized by a countable
regular algebra with local units over any countable field. One can prescribe the class of the identity
whenever \(M\) has an order unit. Indeed one can work over the algebraic closure, taking for
\(\mathcal D\) an ultramatricial category. Such a category is the limit of categories of finite tuples
of finite dimensional vector spaces under the direct sum functors of a simplicial presentation.

A pointing is a specified order unit. The scaled monoid of a unital ring $R$ is $(V(R),[R])$. By a
central quotient we mean a quotient by an ideal generated by central idempotents, possibly infinitely
many. A single realization can account for an entire class of pointed monoids.

\par\noindent\textbf{Theorem C.}\ \itshape
For every countable field there is a countable unital regular algebra whose nonzero central quotients
have as their scaled monoids exactly the nonzero countable pointed conical tame refinement monoids, up
to pointed isomorphism.
\par\normalfont

\subsection*{Classification in a fixed fibre}
We use the usual Borel spaces of countable structures, with operations and relations coded by their
tables. Graphs are simple and undirected. Morita equivalence for rings with local units means
equivalence of the categories of unitary modules, or equivalently additive equivalence on finitely
generated projectives. An element $x$ is \emph{finite} if $x+y=x$ implies $y=0$, and \emph{regular} if
$2x\le x$ in the algebraic preorder. These adjectives refer to elements of the monoid. A prime is a
nonzero $p$ such that $p\le x+y$ implies $p\le x$ or $p\le y$. A monoid is primely generated if every
element is a finite sum of primes.

\par\noindent\textbf{Theorem D.}\ \itshape
Let $M$ be a nonzero countable conical refinement monoid. Assume at least one of the following.
(i) $M$ is tame and has a nonzero finite element,

(ii) $M$ has an order ideal $I$ such that both $I$ and $M/I$ are dimension monoids,

(iii) $M$ is realizable by a regular ring with local units and contains an atom, a nonzero element
that is not a sum of two nonzero elements,

(iv) $M$ is primely generated,

(v) all elements of $M$ are regular, or

(vi) $M$ is tame and has no nonzero regular element.

There is a Borel assignment \(G\mapsto R_G\) on graphs with vertex set \(\mathbb N\) to countable
regular rings with local units and \(V(R_G)\cong M\) such that \[G\cong H\quad\Longleftrightarrow\quad
R_G\cong R_H
\quad\Longleftrightarrow\quad R_G\text{ and }R_H\text{ are Morita equivalent}.\] If $M$ has an order
unit, the rings can be taken unital with that prescribed class. The family contains a ring into which
all its members embed by maps inducing the identity under the chosen identifications with \(M\).
\par\normalfont

We prove Theorem D in two steps. In cases (i)--(iii) we can change coefficients on a nonzero order
ideal. The ideal need not be invariant under automorphisms of the monoid. In cases (iv)--(vi) we
obtain functors on whole stages, compatible with embeddings of coefficient fields. Section~\ref{quot}
also gives a single algebra among whose central quotients the reductions in (i) can be carried out for
every such pointed monoid.

\subsection*{Primitive extensions}
For any conical monoid $M$ define
\[
           S(M)=\{0\}\sqcup(\mathbb Q_{>0}\times M),
 \qquad (r,x)+(s,y)=(r+s,x+y),
\]
with a new zero. This construction allows us to prescribe a quotient ring in advance and to vary the
extension while controlling the entire monoid.

\par\noindent\textbf{Theorem E.}\ \itshape
Let $T$ be a nonzero countable unital regular algebra over a countable field $k$. There is a Borel
family of countable primitive unital regular $k$-algebras $A_G$ with centre $k$, indexed by graphs on
$\mathbb N$, and exact sequences
\[
         0\longrightarrow J_G\longrightarrow A_G
          \longrightarrow T\longrightarrow 0.
\]
The ideal $J_G$ is simple and essential. Under the identifications
\[
 V(J_G)\cong\mathbb Q_{\ge0},\qquad
 (V(A_G),[A_G])\cong\bigl(S(V(T)),(1,[T])\bigr),
\]
the quotient induces projection to the second coordinate. The first coordinate gives a faithful
rational rank. Moreover
\[
 G\cong H\quad\Longleftrightarrow\quad A_G\cong A_H
 \quad\Longleftrightarrow\quad A_G\ \text{and}\ A_H\ \text{are Morita equivalent}.
\]
All members embed into one member by unital maps inducing the identity on the marked monoid and on $T$.
\par\normalfont

Theorem E concerns the fibre of $S(V(T))$. The quotient still has its original monoid $V(T)$. In
Corollary~\ref{wildhost} we choose $T$ so that every $A_G$ has every nonzero countable unital regular
$k$-algebra as a quotient. This gives a single wild fibre with both properties. The choice of field
matters in the wild case. Ara and Goodearl \cite[Proposition 4.6 and Theorem 5.5]{AGW} exhibit a
monoid realizable over every countable field but over no uncountable field. In our construction the
graph field occurs in the centres of corners of the least ideal. The centre of the entire algebra
remains the prescribed field.

\subsection*{Organization}
Section~\ref{tools} gives the categorical constructions. Sections~\ref{tame} and~\ref{ext} prove
Theorems A and B. Sections~\ref{graphs} and~\ref{exact} prove Theorem D. The proof of Theorem E in
Section~\ref{rational} uses only the graph fields from Section~\ref{graphs}. Section~\ref{quot} proves
Theorem C. Section~\ref{test} reduces the remaining countable realization problem to a single stably
finite monoid with rational group completion.

\section{Finite diagrams and indices}\label{tools}

We use commutative monoids with zero, algebraic order \(x\le y\) meaning \(x+z=y\), and finitely
generated projective right modules. An order unit is an element whose multiples are cofinal in this
order. \(\operatorname{Gr}\) denotes group completion. A small additive idempotent-complete linear
category is called regular when each arrow \(a\) admits \(b\) with \(aba=a\). Equivalently, the
endomorphism rings of finite sums are regular. Images and kernels then split. Its \(V\) is the monoid
of isomorphism classes under direct sum. The finite-support matrix ring on a generating family has
that same \(V\) since each matrix idempotent is supported on a finite subfamily. We freely take sums
and split idempotents after specifying generating objects.

We take $\mathbb N$ to contain zero. An order ideal is a hereditary submonoid. The quotient by $I$
identifies $x,y$ if $x+a=y+b$ for some $a,b\in I$. In Sections~\ref{tools}--\ref{ext} we work over a
countable algebraically closed field unless otherwise indicated. An order ideal of $V$ corresponds to
the full subcategory on its classes, closed under sums and summands. For a morphism $a$ we call an
inverse between chosen complements of the kernel and cokernel, extended by zero on the cokernel, a
normalized inverse. It satisfies both $aba=a$ and $bab=b$.

\subsection{Passage to a countable category}\label{limit}
We use categories whose objects are words in a countable alphabet, with concatenation as direct sum.
This entails no restriction if every object is isomorphic to such a sum. A finite diagram consists of
finitely many morphisms and equations involving their sums, scalar multiples and composites,
identities and the canonical injections and projections. A lift to another category assigns words to
letters and morphisms to the indicated morphisms, respecting the equations and the specified canonical
maps. We use no injectivity requirement.

\begin{lemma}\label{diagonal}
Suppose we can construct successive countable regular categories $\mathcal C_i$ with homomorphisms
$\omega_i:V(\mathcal C_i)\to M$ as follows. After any finite diagram and any finite list of pairs of
words of equal $\omega_i$-class have been specified, we can choose the next category and lift the
diagram, preserving the $\omega_i$-class of every word. For each listed pair the two images must be
isomorphic in the next category. Assume also that every element of $M$ occurs at some stage of every
such construction. Then $M$ is realized by a countable regular category.
\end{lemma}

\begin{proof}
For each stage enumerate its words and its ordered pairs of words. At step $n$ visit the first $n$
entries from each of the first $n$ stages, using the intervening substitutions. Request the canonical
maps of each visited word and its decompositions, and list the visited pairs of equal class. As soon
as a listed pair has isomorphic images include an isomorphism and its inverse with both equations in
the next diagram.

Keep every morphism already selected, represented by the triple of its current source, target and
value. Merge equal triples and retain the images of all equations previously imposed. On the finite
list inherited at the beginning of a step include every currently defined sum and composite,
negatives, identities, the first $n$ scalar multiples and an inner inverse with its equation for each
morphism. For every current idempotent include a splitting to a word with both equations. Include the
values of intermediate operations in all equations. New morphisms are processed at the following step.

Take the set limits of words and of the retained triples. Any finite list with specified coincidences
of endpoints occurs at a common stage with those coincidences. Operations on the limit are well
defined since all recorded values persist and two evaluations of the same expression agree at a common
later stage. Every instance of a category, linearity or biproduct axiom holds there. A limit
idempotent becomes an actual idempotent once its square has been evaluated and the resulting equality
has occurred. Thus idempotents split and every arrow has an inner inverse. An isomorphism gives equal
classes because its inverse equations hold at some stage. The pair requests give the converse, and the
occurrence hypothesis gives surjectivity.
\end{proof}

We use two variants. If $V(\mathcal C_i)=M_i$ and $M=\underset{\longrightarrow}{\lim} M_i$ with the given substitutions
inducing the connecting maps, it suffices to request an isomorphism whenever the two current classes
in $M_i$ agree. Every pair of equal limit class is revisited after that happens. Also, if all lifts
fix a common full subcategory, we may include its morphisms successively. It stays full in the limit
since every morphism between its objects already belongs to it at a common stage. A word of order-unit
class generates under sums and summands, so its endomorphism ring gives a unital realization.

\subsection{An index calculation}\label{idx}
In each operator construction we have a full additive summand-closed category $\mathcal D$ of
coefficient objects. The ideal of finite morphisms consists of maps factoring through its objects. Any
finite family of these maps is supported on summands in $\mathcal D$ at its endpoints. This will
follow either by taking finite subspaces or by taking a finite initial segment of the summands. Such
an ideal is regular. If the quotient is regular, so is the category before idempotent completion.
Indeed, for $d=a-aba$ in the ideal and $dhd=d$, an inner inverse of $a$ is $b+(1-ba)h(1-ab)$.

For an arrow $a$ invertible in the quotient, the identity maps of its split kernel and cokernel factor
through coefficient objects, by using an inverse modulo the ideal. Put
\[
 \operatorname{ind}a=[\ker a]-[\operatorname{coker}a]\in\operatorname{Gr}V(\mathcal D).
\]
The exact sequence

\[
0\to\ker a\to\ker(ba)\to\ker b\to
\operatorname{coker}a\to\operatorname{coker}(ba)\to\operatorname{coker} b\to0
\]

splits into short split sequences. Hence the index is additive. A finite perturbation does not change
it, since we may postcompose both arrows with projection away from a coefficient summand containing
the image of their difference. An isomorphism $X+A\to Y+B$ with $A,B$ coefficient objects has an upper
left block $a:X\to Y$ invertible in the quotient. Eliminating its invertible part gives
\begin{equation}\label{balance}
 \ker a+A\cong\operatorname{coker}a+B .
\end{equation}
Conversely this isomorphism and the invertible part of $a$ give an isomorphism of the two sums.
Equality of the corresponding classes in the group completion suffices here only when the coefficient
monoid is cancellative or one has supplied the necessary stabilizing summands.

\subsection{Simultaneous correction of shifts}
An operator chosen separately for each scalar need not come from a single operator. The following
calculation lets us combine the choices while controlling the rows and columns of the inverses.

\begin{lemma}\label{schur}
Let $T_*$ act on $Z$, let $c_1,\ldots,c_h$ be distinct scalars and write
$F_i=T_*-c_i+A_i B_i$ with $B_i:Z\to D_i$ and $A_i:D_i\to Z$.
Put $D=\bigoplus_i D_i$. There is an operator $T'$ on $Z\oplus D^{\oplus h}$ with Schur complement
$F_i$ at $c_i$. If $S_i$ is a normalized inverse of $F_i$, a normalized inverse of $T'-c_i$ can be
chosen with upper left block $S_i$.
\end{lemma}
\begin{proof}
Choose distinct $\mu_j$ outside the list and solve
\[
 -\sum_j(\mu_j-c_s)^{-1}b_{ji}=\delta_{si}.
\]
The Cauchy matrix is nonsingular by clearing denominators and counting roots. Let
$H=\operatorname{diag}(\mu_j1_D)$, let $C$ repeat the column $(B_i)_i$ in each copy of $D$, and let
the restriction of $R$ to the $j$th copy of $D$ be the row $(b_{ji}A_i)_i$. With $H_i=H-c_i$ we have
\[
 T'=\begin{pmatrix}T_*&R\\ C&H\end{pmatrix},\qquad
 T'-c_i=
 \begin{pmatrix}1&RH_i^{-1}\\0&1\end{pmatrix}
 \begin{pmatrix}F_i&0\\0&H_i\end{pmatrix}
 \begin{pmatrix}1&0\\H_i^{-1}C&1\end{pmatrix}.
\]
Invert the triangular factors in reverse order with $\operatorname{diag}(S_i,H_i^{-1})$ in the middle.
The normalized inverse is
\[
 \begin{pmatrix} S_i&-S_iRH_i^{-1}\\-H_i^{-1}CS_i&H_i^{-1}+H_i^{-1}CS_iRH_i^{-1}\end{pmatrix}.
\]
If $E,G$ are the kernel and cokernel projections of $F_i$, those of the new operator are
\begin{equation}\label{projection}
 \begin{pmatrix}E&0\\-H_i^{-1}CE&0\end{pmatrix},
 \qquad \begin{pmatrix}G&-GRH_i^{-1}\\0&0\end{pmatrix}.
\end{equation}
The off-diagonal blocks of the inverse are $-S_iRH_i^{-1}$ and $-H_i^{-1}CS_i$. These formulas apply
to the individual summands of the defect projections as well.
\end{proof}

\subsection{Substitution of a full subcategory}
The same operation will attach a quiver to an existing category and later change the coefficient field
on an ideal.

\begin{proposition}\label{subst}
Let $\mathcal B$ be a full additive subcategory of a regular category $\mathcal C$, closed under
direct summands, and let $F:\mathcal B\to\mathcal D$ be an additive functor (linear in the linear
version) to a regular category. Freely identify each $B$ with $F(B)$ by isomorphisms natural on
$\mathcal B$. After taking finite sums and splitting idempotents, the resulting category $\mathcal E$
is regular, $\mathcal D$ embeds fully, and
\[
 V(\mathcal E)\cong V(\mathcal C)\amalg_{V(\mathcal B)}V(\mathcal D).
\]
\end{proposition}
\begin{proof}
In the additive version use tensors over $\mathbb Z$ in place of the ground field throughout. For
objects $X,Y$ of $\mathcal C$ adjoin to $\mathcal C(X,Y)$ the tensors
\[
 \mathcal C(B',Y)\otimes_k\mathcal D(FB,FB')\otimes_k\mathcal C(X,B)
\]
summed over $B,B'$ and balanced over $\mathcal B$ at both ends of the middle factor. Identify
$u\otimes F(b)\otimes w$ with $ubw$. For one endpoint in $\mathcal D$ use the corresponding two
factors. Between two objects of $\mathcal D$ use just the given morphisms. Products contract every
intervening $\mathcal C$-map between objects of $\mathcal B$ by applying $F$. Associativity follows
from functoriality and balancing. These rules both evaluate arbitrary paths and preserve the defining
identifications, giving the asserted free construction and fullness.

For a finite list of maps from and to objects of $\mathcal B$ at $X$, split off the image of the
combined incoming map and then, on the complement, the coimage of the combined outgoing map. Both are
summands of objects of $\mathcal B$. Thus all the terms through $\mathcal D$ in any finite list are
supported on summands in $\mathcal D$. The quotient is $\mathcal C$ modulo the ideal through $\mathcal
B$ and is regular. Section~\ref{idx} gives regularity.

An idempotent in the quotient lifts in $\mathcal C$. For a lift $a$ choose $aba=a$, put $p=ab$ and use
$p+pa(1-p)$. This is idempotent because $pa=a$, and its image is $\bar p+\bar a-\bar a\bar p=\bar a$
since $\bar a^2=\bar a$. For an idempotent in the new category apply this to its quotient, extending
the lift by zero on the $\mathcal D$-part. Support the difference on finite summands separately in the
image and complement of the lift. Off these summands the idempotents coincide, and on them the new
idempotent splits in $\mathcal D$. This proves generation by the two monoids.

Finally lift the quotient of an isomorphism $X+D\cong Y+D'$ to an arrow $X\to Y$ in $\mathcal C$. Its
kernel and cokernel belong to $\mathcal B$. Identify the two copies of its invertible part and split
off the same $\mathcal B$-summand on both copies supporting all the corrections. The complement is
unchanged and the remaining isomorphism belongs to $\mathcal D$. Adding back the common complement
gives the equality in the pushout, without cancellation.
\end{proof}

\section{Tame refinement monoids}\label{tame}

There are two types of primes in the finite presentation of \cite{AP}. At regular primes we arrange
that graph expansions realize the required equations. At a free prime the relations prescribe several
kernels and cokernels of shifts of a single operator. We first obtain the right differences of classes
in the group completion. Separate corrections give the required kernels and cokernels at each of
finitely many scalars. A Cauchy matrix allows us to realize all the corrections as Schur complements
of one operator. This last step also works when some maximal primes in the image are regular.

\subsection{The monoid at a finite stage}\label{finite}

A countable tame conical refinement monoid is a sequential limit of finitely generated conical
refinement monoids. From a directed presentation select stages capturing successive target elements
and equalizing finitely many target-valid equalities from previous stages, diagonally over their
countable lists. We may divide each stage by the order ideal going to zero in the limit. The quotient
congruence is equality after adding possibly different ideal terms. It preserves refinement by
refining such a lifted equality and omitting the ideal rows and columns. The limit stays the same, and
each map is now zero-reflecting. The zero monoid is immediate.

We use the \(I\)-system description \cite[Definition 1.1, Theorem 2.7 and Proposition 2.9]{AP} of a finitely generated stage \(A\) by a finite poset of
points with finitely generated abelian groups \(G_p\). At regular points the letters are the group
\(G_p\), with its own zero a genuine nonzero letter. At free points the letters are \(\mathbb
Z_{>0}\times G_p\). Their group completions are \(H_p=G_p\) and \(H_p=\mathbb Z\oplus G_p\)
respectively. For \(q<p\) the transfer \(t_{pq}:H_q\to G_p\) composes along chains. Adding a lower
letter to an upper one adds its transfer to the latter. At free points the lower monoid maps onto
\(G_p\) as a monoid. The letter \((1,0)\) will be called the mark at the point. In a direct sum of
objects we also use \(+\) for \(\oplus\).

The support of a word is the downset of its letters. At a fixed support \(D\) equality is equality in
the abelian colimit of the \(H_p\) over \(D\), with positive integer coordinates at the free maxima.
Indeed collapse a word onto the maxima. The remaining relations in the group presentation are
differences of transports from a common lower point to two maxima, obtained by eliminating each lower
generator at a chosen maximum. They are generated with both signs by actual lower letters. Move such a
letter between maxima by subtracting its transfer and extracting it on one side and adding it on the
other. The positive integer coordinates are unchanged. This also proves that the group completion of
the monoid on a downset is that group colimit.

Two consequences will be used. If \(A_{<p}\) denotes the strict lower monoid at a free point \(p\),
set \[N_p=\ker(\operatorname{Gr} A_{<p}\to G_p).\] The submonoid of \(A_{<p}\) mapping to zero in
\(G_p\) will be called the positive kernel. It is finitely generated. Pull it back to \(\mathbb N^d\)
on a finite generating set and use Dickson's lemma and subtraction of comparable kernel vectors. It
generates \(N_p\) as a group and is cofinal in the following sense. For any lower \(a\) choose a lift
of the negative transfer of \(a\). If \(a,b\) have equal transfers the same complement works for both.
Hence the free point can be attached by a mark absorbing the positive kernel generators. This is
equivalent to the original presentation, since \(p+a+z=p=p+b+z\) implies \(p+a=p+b\) by computing
\(p+a+b+z\) in two ways.

For an arbitrary support \(D\) let \(S\) be its free maxima and put \(L=D\setminus S\), including the
regular maxima. Two elements at this support with equal free multiplicities have equal classes
precisely when their lower terms agree in
\begin{equation}\label{lower}
\operatorname{Gr} A_L\big/\sum_{w\in S}\operatorname{im} N_w.
\end{equation}
 This follows by adjoining the free group completions to the lower colimit, using surjectivity. If
\(Y\) has support \(D\), every class \(a\) supported in \(L\) has a complement \(b\) supported there
with \(Y+a+b=Y\). For a generator below a free maximum use the positive kernel. For one on or below a
regular maximum use an inverse to its transfer at that maximum. Add such complements. In particular
any finite list of objects of this ideal can be made simultaneous summands of \(Y\), with a remaining
copy of \(Y\) after adding a suitable complement. This holds also for lower objects of nonregular
class.

\begin{proposition}[Finite homomorphism data]
For two explicitly given finite $I$-systems with finitely generated abelian groups the homomorphisms
of the corresponding monoids admit an effective finite list of semilinear parameter sets, disjointly
indexed by supports of generator images.
\end{proposition}
\begin{proof}
Present the source in increasing order. At a free point use the mark and the positive kernel
absorptions above. The kernel vectors can be computed by introducing integer slack variables for
congruences, writing signed variables as differences of nonnegative ones and projecting a Hilbert
basis of the resulting homogeneous system by Gordan's lemma. At a regular point use its local identity
$e$, pairs of signed group generators, the relations $e+e=e$, $e+g=g$ for each signed generator,
$g+(-g)=e$, and the group relators with right side $e$. Include $e+a=t(a)$ for each lower generator,
writing the transfer as a group word with local identity. These imply the corresponding rule for every
upper letter. The preceding presentations therefore suffice.

Choose a target downset for each generator, allowing empty support for zero. At each nonempty support
the coordinates are positive free multiplicities and an arbitrary element of \eqref{lower}, by
surjectivity of lower transfers to free maxima and the presence of the local identities at regular
maxima. Compute these groups in Smith coordinates, choosing canonical torsion residues. Addition takes
unions of supports and adds the images under the fixed group maps to the colimit on the union. For
each relation check equal support unions and impose the resulting linear equations and congruences.
These sets are effectively semilinear by Presburger arithmetic and each assignment gives exactly one
homomorphism. This answers the description requested in \cite[Problem 8.2.2]{ABCPV}. It makes no claim
of joint linearity of composition.
\end{proof}

\subsection{Adjoining a free prime}\label{adj}

We adjoin points in a linear extension of the order. The category on a downset consists of all
summands of words supported there. For pairings of scalar spaces with separating duals we use the
following observation. Any finite lists of vectors and covectors lie in perfectly paired
finite-dimensional subspaces. First enlarge the covector list to separate the given vector space, then
extend the vectors to a basis dual to a basis of the enlarged covector space, retaining their original
span. This provides projections supporting both lists.

Fix a lower category, and a finite downset of coefficients. Let \(L\) be the corresponding monoid.
Write \(N=\ker(\operatorname{Gr}L\to G)\) for the desired free point. Work over an algebraically
closed infinite field \(K\). Choose finitely many distinct points \(c\in K\) with labels
\[n_c=[A_c]-[B_c]\in N,\] including the positive kernel generators with \(B_c=0\). Additional labels
in \(N\) are arbitrary. Unspecified labels are zero. On the coefficient objects take sectors \[
P_c\otimes A_c,\quad O_c\otimes B_c,\qquad
P_c=(t-c)^{-1}K[(t-c)^{-1}],\quad O_c=K[t]_{(t-c)}.\] Include countably many bilateral sectors
\(K(t)\otimes Q\) for each individual lower generator \(Q\). On \(P_c\) let \(T\) act by \(t\) with
the regular part discarded, on \(O_c\) and the bilateral space by multiplication. On \(P_c\),
multiplication by \(t-c\) drops the coefficient of \((t-c)^{-1}\) and shifts the other basis vectors
down one place. On \(O_c\) its image has complement \(K\cdot1\). Thus the kernel and cokernel of
\(T-c\) are \(A_c\) and \(B_c\), respectively. On a principal part at a different point the shift is a
nonzero scalar plus a locally nilpotent operator, and on every other summand it is invertible as well.
Write \(S_c\) for the inverse between the standard complements, zero on the cokernel. At points at
which both defect objects vanish take the actual inverse. All of these descriptions concern the formal
sum of sector spaces.

Adjoin an object with symbol field \(K(t)\) and these lifts of \(t,(t-c)^{-1}\) modulo finite
operators. A sector \(W\otimes Q\) denotes copies of \(Q\) indexed by a scalar basis. Finite operators
between sectors are finite sums of scalar rank-one maps tensored with lower arrows on finitely many
pairs of sectors. Old objects are one-dimensional sectors for cross arrows. Use a separating subspace
of the algebraic dual on each space containing coordinate functionals, the defect functionals, and
closed under precomposition by \(T,S_c\) on that sector. One may take their generated span, countable
over a countable field. The endomorphisms are pairs of a symbol and an operator lifting it, differing
from a chosen rational expression by finite operators. This is well defined since all \(T-c\) are
invertible modulo these operators, and \(K(t)\) is the localization of \(K[t]\) at the nonzero
polynomials. Empty sector spaces retain the formal symbol. For example, the product of a row and a
column on a single sector is the scalar pairing times the identity of its coefficient object. Rows and
columns belonging to distinct sectors have product zero in this order. The old category is full. For
coefficients of a specified downset we use only sectors there, with arrows to other old objects
through their lower coefficient maps.

Every finite family in the finite ideal is supported in a finite corner over the old category by
choosing finite perfectly paired subspaces. Thus the enlarged category is regular. An idempotent
diagonalizes over the symbol field by elementary changes of basis (adjust the determinant on a
diagonal slot), which lift invertibly. Cut off the remaining finite perturbation separately on each
side of the diagonal. At rank \(m>0\) the class has form \((mX-A)+B\) with \(X\) the new object and
\(A\) a removed finite lower summand. In the lower downset with the new point attached the invariant
is \([B]-[A]\) modulo \(N\).

Apply Section~\ref{idx} in the subcategory on the lower downset and the new point. Elementary symbol
matrices lift to automorphisms, and a normalized inverse has the negative index. The index of a symbol
matrix is therefore the sum of indices of its diagonal factors after elementary reduction. For \(h\in
K(t)^\times\) this is \(\sum_c\operatorname{ord}_c(h)n_c\). The indices give exactly \(N\). An
isomorphism of two normal forms induces this index comparison by splitting the common image of its top
block and comparing the remaining kernel, cokernel and finite additions. For the converse it is enough
to use the positive labels. Given the removed summand \(A\), choose \(C\) so \(A+C\) is in the
positive kernel. Express it as a sum of the positive generators. The corresponding product of powers
of \(T-c\) is a split epimorphism with kernel isomorphic to \(A+C\) by the split composition formula.
Use it on one copy in \(mX\). Inside its kernel choose the indicated copy of \(A\). This placement and
the original placement of \(A\) are conjugate by a finite automorphism. Choose a common supporting
finite corner, take a fresh disjoint copy of \(A\) in bilateral sectors, and successively swap each
placement with that copy. Thus \(mX-A\) is isomorphic to \(mX+C\) (any two complements to a given
split inclusion are isomorphic). Each positive generator is absorbed by the epimorphism for its own
label. The transfer argument of Section~\ref{finite} now gives all asserted identifications.
Conversely, for an isomorphism \(mX+B\cong mX+B'\) its top block has kernel \(H\) and cokernel \(J\)
in the strict lower category. Eliminate the invertible block by elementary operations to get
\(H+B\cong J+B'\). As \([H]-[J]\in N\), no extra relation arises. The upper component is exactly
\(\mathbb Z_{>0}\times G\).

When other incomparable old objects are present, generation still follows from the same cut. An
isomorphism with external additions splits on the common top block, leaving an actual isomorphism of
old terms plus finite lower corrections. The index comparison is in the group of the indicated lower
downset. Explicitly, if $H+B\cong J+B'$ remains and $t(H)=t(J)$, choose a lower $C$ transferring to
$-t(H)$. Then
\[
 mX+B=mX+C+H+B=mX+C+J+B'=mX+B'
\]
in the presented monoid, without cancellation. Thus the only new monoid relations are the stated lower
absorptions.

\subsection{Regular primes and quiver presentations}\label{regprime}

In the regular case we need a positive integer presentation matrix with a specified number of columns.
Extra free abelian summands allow us to obtain such a presentation without changing the limit.

Replace a finite stage by a retract enlargement \(A^\sharp\). At regular points only replace \(G_p\)
by \(G_p\oplus\mathbb Z^{d_p}\). Write \(\iota,\pi\) for the inclusions and projections, extended by
the identity on the free multiplicity. Use transfers \(\iota_p t_{pq}\pi_q\). They compose, and free
surjectivity persists. We get monoid maps \(s,\pi\) with \(\pi s=1\), both preserving support. Use
stage arrows \(s_{i+1}f_i\pi_i\). Their limit is the original limit since every element lands in the
section at the next step.

Build the stage in increasing order of the points. The generating objects are the free marks of
Section~\ref{adj} and the upper graph vertices described below. Keep all earlier objects. At a regular
point \(p\) take a separate vertex, called a port, for each earlier generating object strictly below
\(p\). Give it the value in \(G_p\) of the transfer of its projected class. Start with a finite
abelian presentation of \(G_p\), with rows for generators and columns for relations. Add a row for
each port and a relation equating it to its prescribed value. If there are more columns than nonport
rows, add unconstrained nonport rows until these numbers agree. This determines \(d_p\). In the
opposite case add zero relations. Add one more nonport generator and one relation summing all rows
once, defining the new generator. Add multiples of this last column to the others to make every entry
strictly positive. Denote the matrix by \(B\). The upper vertices are the nonport rows. For each upper
vertex \(i\) prescribe the graph decomposition \[i\ \cong\ i\oplus B_i,\] where \(B_i\) is column
\(i\), and the displayed copy is a distinguished loop. Ports have no decomposition. In the convention
of \cite[equation (3.1)]{AB}, a real arrow acts on right projectives from the vertex being decomposed
to one of the summands. Thus a port is a vertex with no incoming edges.

The graph monoid has a free port part. Words containing an upper letter are classified by the cokernel
of \(B\). Indeed, if the multiplicity vectors differ by \(Bz\), expand once at an upper vertex
\(i\) on the first side and \(j\) on the second. Every color now occurs and the difference
is \(B(z+e_i-e_j)\). Expand on the second side according to the positive part of this new
coefficient vector and on the first according to its negative part. The distinguished loops
retain every vertex needed for these expansions. The graph algebra of
\cite[Proposition 2.5 and Theorem 4.2]{AB} is regular with this monoid. The ports are mutually orthogonal scalar objects by the path
description (a real path ending at a port in the incoming decomposition convention must be trivial,
and a ghost beginning there must be trivial). Apply Proposition~\ref{subst} to the category of sums of
ports, sending each port to its assigned earlier object by scalar matrices. On the lower downset with
\(p\) added the upper group is exactly the prescribed enlarged group since every lower generator acts
by its assigned transfer. With all earlier points present the pushout simply adjoins these same
relations. In particular every projective is represented by a word, including after splitting
idempotents. At free points the same conclusion follows from Section~\ref{adj}. Choices of graph sizes
and monoid classes are independent of extra labels at free points.

\subsection{The finite lifting problem}\label{diag}

From now on work over a fixed countable algebraically closed field \(K\) containing \(k\). At a source
stage constructed as above take finitely many arrows between words and finitely many true equations
involving sums, scalar multiples, products, identities and biproduct maps. Given a stage monoid map
\(f\) into the next enlarged monoid, we claim that one can choose its extra free labels and assign
images to these arrows satisfying the equations, sending each generator to a fixed word of class \(f\)
of that generator. All choices of decompositions below can be transported back to these fixed words by
isomorphisms.

We first reduce the given equations to finitely many relations at each point. Use the full subcategory
on words. At a graph adjunction the presentation in Proposition~\ref{subst} gives finite proofs of all
equalities by linearity, composition in the two categories and the specified identifications. Thus it
suffices to realize the finitely many defining relations used in the graph category with the assigned
port objects and to keep finitely many old equations. At a free adjunction use the old arrows,
\(T,S_c\), and the columns \(i_u:Q\to X\) and rows \(p_l:X\to Q\) of each sector. Impose linearity and
contraction \(p_l i_u=l(u)1_Q\) on that sector and zero across sectors. Impose their actual left and
right actions by \(T,S_c\) and \[S_c(T-c)=1-E_c,\qquad (T-c)S_c=1-F_c,\] where \(E_c,F_c\) are the
standard kernel and cokernel projections written as column-row products. Include the zero actions of
the normalized inverse on the defect sides.

These relations suffice. The span of products of a column, an old morphism and a row is an ideal in
the new corner by the action rules. Modulo it the presentation gives exactly \(K(t)\) by localization,
since all polynomials split and the formal symbol gives the reverse map. A zero-symbol expression
therefore reduces by a finite derivation to tensors. Their only linear relations follow by
multilinearity and old equalities, as can be tested by finite dual bases on each sector. The mixed
spaces reduce in the same way, with one endpoint omitted. This gives a finite list of required
vectors, functionals, actions, contractions and points \(c\), and finitely many old equations. Include
all active points and all defect vectors and functionals, and both arguments and results of every
required action. One need not close these lists under further actions.

Descend to the bottom before constructing any images. The extra labels requested in Section~\ref{free}
depend only on these lists and the monoid map. They can all be installed at once, with separate points
for different requests. Then ascend through the source adjunctions. Earlier expressions occurring in
several proofs have one common assignment. No assertion about a homomorphism on the entire source ring
is needed.

\subsection{Lifting at a regular prime}\label{regular}

Write \(B_S\) for the positive source matrix. All upper vertices generate the same order ideal and are
regular in the monoid sense. Thus their images have common support \(D\) with exclusively regular
maxima (a free maximal coordinate cannot satisfy \(2x\le x\)). We use zero-reflecting arrows, so \(D\)
is nonempty. Put \(L=D\setminus\max D\). Each port image has support contained in \(D\).

Write the image of each upper vertex and each port as a word of upper colors at the target maxima plus
an old word on \(L\). Each upper image can have strictly positive counts of every upper color by
expanding once at each maximum. Form the matrix \(X\) of these columns with lower terms initially read
in \(\operatorname{Gr} A^\sharp_L\). Write \(B_T\) for the concatenated target maxima matrices with
port rows interpreted as actual lower classes. The group completion on \(D\) is \[\left(\mathbb
Z^{\text{upper colors}}\oplus\operatorname{Gr} A^\sharp_L\right)/\operatorname{im} B_T.\] Indeed
present the lower monoid first and eliminate the private ports by substitution. Hence \[XB_S=B_T Y\]
for an integral matrix \(Y\) with possibly negative entries. Expand the upper images by \(C\) target
columns, leaving port images unchanged. This replaces \(X\) by \(X+B_TC\) and \(Y\) by \(Y+CB_S\).
Large equal positive entries of \(C\) on all source upper columns make \(Y\) positive. These
expansions are possible since roots of all colors are retained.

We still need the lower equalities in the monoid itself. For each column choose a common stabilizer
witnessing the equality in group completion. Increase \(C\) again by \(C'\) of the same form. This
adds exactly the same lower word from \(B_TC'B_S\) to both sides. Every lower generator occurs at a
port below some maximum, every target column of that block contains the port and every source column
contains upper rows. Consequently the added words dominate the finitely many stabilizers. This proves
actual equality on the lower rows.

For the decomposition at \(i\), reserve its entire resulting lower word \(W_i\) for the distinguished
loop by identity. Expand its upper roots by column \(i\) of the resulting \(Y\), retaining roots.
Match the upper leaves by color with the upper slots in \(i+B_{S,i}\), and the exits by the proved
lower isomorphism with the lower slots in \(B_{S,i}\). This gives the graph isomorphisms. In the
direction from roots to summands, upper-to-upper entries are real target paths, lower-to-upper entries
vanish, and lower-to-lower entries on upper-vertex arrows are identities or zeros. Upper-to-lower
entries can be arbitrary. The ports are separate terminal slots. Multiply real arrows by a common
nonzero scalar \(\lambda\) to be chosen below and their inverse components by \(\lambda^{-1}\).

To check the rational localization, separate port slots first by triangularity. For a path matrix with
invertible augmentation the port diagonal is scalar. On the other slots split off the \(W_i\) by
triangularity. Their diagonal block is a scalar polynomial matrix on the copies of each \(W_i\),
invertible at \(\lambda=0\) and hence except for finitely many choices of \(\lambda\). The upper
diagonal separates by target maximum. Each block is a matrix of real target paths whose target
augmentation is invertible outside a finite set, since at \(\lambda=0\) this augmentation is already
invertible. Complete vertex corners by the identity on the complementary summands and use \cite{AB}.
The universal localization in \cite[Section 2 and Theorem 4.2]{AB} has a presentation obtained by
adjoining decomposition inverses and inverses for path matrices with invertible augmentation, with
their two inverse equations. Any finite set of proofs uses only finitely many such matrices. Choose
\(\lambda\) avoiding the union of their exceptional sets and zero. The same choice works for every
occurrence of an arrow in these proofs. Conjugate back to the assigned objects, in particular on all
ports. The free identification now preserves the finite proofs of Section~\ref{diag}.

\subsection{Lifting at a free prime}\label{free}

Let \(Y\) be the assigned word for the mark, \(D\) its support, \(S\) its free maxima and
\(L=D\setminus S\). Every source lower generator has image supported in \(L\), because a word
containing it is absorbed and free maximal multiplicities cannot change. In particular \(L\) may
contain regular maxima of \(D\). Denote the finite set of tested source points by \(F\). For \(c\in
F\) let \(a_c,b_c\) be the assigned words of the source defect objects \(A_c,B_c\). By \eqref{lower},
\[[a_c]-[b_c]=\sum_e n_{e,c}\quad\text{in }\operatorname{Gr} A^\sharp_L,\] where \(e\) runs through
occurrences of maximal free marks in a decomposition of \(Y\), and \(n_{e,c}\) comes from the kernel
at its point \(w(e)\). Indeed the source mark plus either defect has the same class. Use zero terms
for repeated occurrences if desired. With no free maximum the left side vanishes.

\textbf{Producing the indices.} Install at \(w(e)\) a new point \(\beta_{e,c}\) of label \(n_{e,c}\),
represented by any difference of lower words there. On occurrence \(e\) use \(h_e(T_{w(e)})\) where
\(h_e\) is a polynomial with value \(c\) and derivative one at \(\beta_{e,c}\) for each \(c\),
avoiding \(F\) at every other active point of that target mark. These are simultaneous congruences
modulo coprime powers of linear factors. Take a nonconstant solution. On the lower remainder use a
scalar outside \(F\). Call the result \(T_0\) on \(Y\). Factoring \(h_e(t)-c\) shows that \(T_0-c\)
has split defects \(H_c,J_c\) in \(L\) with \[[H_c]-[J_c]=[a_c]-[b_c].\] Only the designated simple
root can contribute on each occurrence. All other factors are actual isomorphisms. This also covers a
wholly regular image by the scalar choice.

\textbf{Finite compressions.} Work first on the source scalar spaces sector by sector. Include all the
columns and rows of Section~\ref{diag} in common finite lists. For each \(c\) choose a finite domain
projection \(U_c\) and a finite range projection \(V_c\) supporting both lists, meaning the
projections fix the vectors and their transposes fix the functionals. Require \(T-c\) to be block
diagonal between these splittings, with an isomorphism on the complements, and include both defect
projections on their respective sides. To do this split off the kernel and cokernel first. On the two
remaining spaces \(T-c\) is an isomorphism with inverse \(S_c\), transporting the chosen duals because
both actions preserve them. Pull the finite requirements to one side, take finite perfectly paired
subspaces there and transport the projection back. Only finitely many sectors are needed. Writing
$E,G$ for the defects and $U_0$ for the projection on the domain complement, the projections are
$U_c=E+U_0$ and $V_c=G+(T-c)U_0 S_c$. Thus $(T-c)U_c=V_c(T-c)$ and $S_cV_c=U_cS_c$.

Choose one larger finite projection \(W\) supporting the images and dual images of all these
projections and the lists. Thus \(WU_c=U_cW=U_c\) and likewise for \(V_c\). For empty \(F\) include a
harmless test point. Compress \(T\) to \(W\). The block \(U_c\to V_c\) of \(WTW-c\) is still the
specified one, with no cross terms, and its normalized inverse is the corresponding restriction of
\(S_c\). Tensor each finite space with the assigned word of its sector, using the same letters for the
resulting objects. This uses scalar matrices only. All lie in \(L\).

\textbf{Correcting one test at a time.} Append \(W\) and a complementary lower word to \(Y\) by
Section~\ref{finite} so its class is unchanged. Use \(T_0\), the compression, and a scalar outside
\(F\) on the complement. On this enlarged object the desired correction for test \(c\) will leave
\(U_c\to V_c\) untouched. On the complementary block provisionally set the map \(W-U_c\to W-V_c\) of
the shifted operator to zero. The defects on the complementary block are now \[H_c+(W-U_c),\qquad
J_c+(W-V_c).\] They agree in group completion since \([U_c]-[V_c]=[a_c]-[b_c]\). Choose an actual
common stabilizer \(Q_c\) in \(L\). Append all \(Q_c\) and one further compensating word, again with
generic scalar operator. Write \(Z\) for the whole object and \(T_*\) for its uncorrected operator.
For test \(c\) zero the shifted map on \(Q_c\) alone and match the stabilized defects by an
isomorphism. The result \[D_c=T_*-c+\Delta_c\] is invertible on the complementary block and has
precisely the desired finite block on \(U_c\to V_c\). The change factors through objects of \(L\),
since only finite lower summands, split defects and the stabilizer are involved. It satisfies
\(\Delta_c U_c=V_c\Delta_c=0\). In a factorization \(\Delta_c=A_c'B_c'\) insert the complementary
projections at the two ends so \(B_c'U_c=V_cA_c'=0\).

\textbf{Simultaneous correction.}
Apply Lemma~\ref{schur} to the maps $D_c=T_*-c+A'_c B'_c$. Every common column is killed by $C$ and
every common row kills $R$, since all columns and rows on the lists are supported by the respective
projections for every $c$. The auxiliary objects lie in $L$, so append one more compensating lower
word with a scalar outside $F$ to retain the class of $Y$. Denote the resulting operator by $T'$ and
the normalized inverses supplied by the lemma by $S'_c$. Formula \eqref{projection} leaves the
required kernel and cokernel projections unchanged. Hence both defect equations hold exactly. On a
tested input column for \(S_c\) the middle normalized inverse acts as prescribed on \(V_c\), and the
result belongs to the common list, so the final triangular correction vanishes. The row argument uses
\(U_c\) and the same observation on the prescribed resulting row. For \(T'\) the statement follows
directly from compression and the common annihilations. Contractions are the original scalar
contractions. Transport everything through one isomorphism to \(Y\).

In the notation of Lemma~\ref{schur}, $CE=GR=0$ on the retained defects. For tested input columns $v$
and output rows $w$ of the inverse, $CS_i v=wS_iR=0$ because the prescribed results were included on
the common lists. In particular the auxiliary blocks need not annihilate every \(U_c\) simultaneously.
They annihilate the common lists. Only the individual Schur complement must respect the entire
splitting at its own test. This distinction permits all the tests to coexist.

\subsection{Completion of the tame realization}\label{tamend}

The choices at a target stage are made after the finite diagrams in Section~\ref{diag} have been
specified. The two lifting arguments assign morphisms to these diagrams with the prescribed word
substitutions. Every object class of the enlarged stage has a word representative. Apply the direct
limit variant of Lemma~\ref{diagonal} to the enlarged sequence. Its monoid limit is $M$ by
Section~\ref{regprime}. The ring on the resulting countable category, or the endomorphism ring of a
word representing the specified order unit, gives Theorem A after restriction of scalars.

\begin{corollary}\label{regfield}
Let \(M\) be a countable conical refinement monoid satisfying \(2x\le x\) for every \(x\in M\).
Over any field \(k\) there is a von Neumann regular \(k\)-algebra \(R\) with local units such that
\(V(R)\cong M\) and \(|R|\le\max\{|k|,\aleph_0\}\).
\end{corollary}
\begin{proof}
By Pardo and Wehrung \cite[Theorem 3.1]{PW}, \(M\) is a direct limit of finitely generated
regular conical refinement monoids. As in Section~\ref{finite}, pass to a sequence and divide
out the order ideals mapping to zero. The inequality \(2x\le x\) passes to these quotients,
so only the graph construction is needed.

At each transition extend the current field by one indeterminate and use it for \(\lambda\).
Every nonzero determinant polynomial over the preceding field then stays nonzero. We obtain
functors on the entire stages and can take their ordinary direct limit. The equations for inner
inverses, splittings and isomorphisms pass to the limit and are detected at finite stages.
Restrict scalars to \(k\). The countably many field extensions and graph presentations give
the stated cardinality bound.
\end{proof}

In particular this answers \cite[Problem 8.2.3]{ABCPV}. A cyclic group with an external zero
satisfies \(2x\le x\), and this property passes to finite sums and sequential direct limits.

\subsection{Control of the finite elements}\label{ideal}

For the later application we record an additional choice in the proof of Theorem A. Here $k$ denotes
the algebraically closed coefficient field.

Call \(x\) finite if \(x+y=x\) implies \(y=0\). Let \(J\) be the set of finite elements of the limit.
At any stage a word mapping to a finite element uses only minimal free points. Indeed a regular letter
absorbs its nonzero local identity, and a nonminimal free mark absorbs a nonzero lower word by
surjectivity. These nonzero absorbed classes survive because the maps reflect zero. Conversely sums of
words mapping to finite elements remain finite in the limit. At every later stage they consist only of
minimal free letters, and any absorption would be witnessed at one such stage where the free
multiplicities and support exclude it. Heredity follows by addition. Thus \(J\) is an intrinsic order
ideal. The submonoids on generators mapping into \(J\) form a simplicial system with limit \(J\). A
minimal free letter at one stage alone need not have finite limit class.

On the generators mapping into $J$ take fixed ordered decompositions of their images into minimal free
marks. Each minimal free object has endomorphism field \(k(t)\) with no cross arrows to the other
minimal free objects, since there are no sectors and subsequent adjunctions preserve fullness. For a
minimal free source mapping into \(J\), send its tested variable to a scalar outside the finite list
of poles on the entire assigned word. This is allowed in Section~\ref{free} since there are no lower
constraints. For retained matrices between such words include the entry expressions in
Section~\ref{diag}, and always take scalar matrices to their canonical block amplifications. Schedule
also every scalar matrix over \(k\) on these words by the same diagonal enumeration as
Section~\ref{limit}, tracking its canonical amplifications from its birth stage.

It follows that the full category \(\mathcal B\) on classes in \(J\) is, up to equivalence, the
ultramatricial category over \(k\) of this simplicial diagram. Every retained arrow between its words
becomes scalar at the next step, every scalar matrix occurs after transport, and equality of scalar
matrices is exactly eventual equality under the canonical amplifications. Splittings of matrices give
no further classes. This identification works even for a diffuse dimension monoid with no atoms.

\section{Extensions with dimension monoid quotient}\label{ext}

We turn to Theorem B. In Section~\ref{free} a class could absorb extra summands after compensation.
Here such an addition may alter the class. Instead we remove summands from a lift of a quotient
element, keeping track of every removal.

\subsection{Relations over a quotient element}\label{relations}

Put \(Q=M/I\) and write \(\rho:M\to Q\) for the quotient map. Let \(G=\operatorname{Gr}I\). For \(q\in
Q\) put \[K_q=\{a-b\in G:x+a=x+b,\ a,b\in I,\ \rho x=q\}.\] If \(x,y\) have the same image, refine
\(x+l=y+m\) for \(l,m\in I\). There is a common lift \(t\) with \(x=t+u,\ y=t+v\) for ideal terms
\(u,v\). A finite collection has a common lower lift by iteration. Also any decomposition of \(\rho
x\) into finitely many terms lifts to a decomposition of \(x\) with at most an extra ideal term.
Choose lifts on the other side, add ideal terms for equality and refine. The row at \(x\) supplies the
desired pieces.

If \(x+a=x+b\) and \(\rho y=\rho x\), write \(x=t+u,\ y=t+v\). Refine \(t+(u+a)=t+(u+b)\). Write the
refinement as \(\bigl(\begin{smallmatrix}t'&j\\h&w\end{smallmatrix}\bigr)\). The two off-diagonal
entries give \(t=t'+h=t'+j\) with \(h-j=a-b\) in \(G\), since \(h+w=u+a\) and \(j+w=u+b\).
Consequently \(t+h=t+j\). In fact \(t+a=t+b\), because \(j+a=h+b\) in \(I\) and \(t=t'+j=t'+h\). The
same proof works with any representatives of the difference. Thus \(K_q\) is a subgroup independent of
the lift, \(K_0=0\), and on every lift \(y\) each \(d\in K_q\) has a pair \[y=z+u=z+v,\quad
u-v=d,\quad u,v\in I.\]

For all \(q,r\in Q\) one has
\begin{equation}\label{sum}
K_{q+r}=K_q+K_r.
\end{equation}
 Only containment to the right needs proof. Take lifts \(x,y\) and refine \(x+y+a=x+y+b\) as a three
by three matrix with these ordered margins. Its off-diagonal entries at \((1,2),(2,1)\) have the same
quotient by cancellation in \(Q\). Write them as one common lift plus ideal offsets. Now the first row
and first column share their diagonal entry and that lift. Write the matrix as
\[
\begin{pmatrix}d&t+u&l\\t+v&e&m\\s&w&z\end{pmatrix},
\qquad u,v,l,m,s,w,z\in I .
\]
Comparing the first row and column gives \((u+l)-(v+s)\in K_q\), since \(d+t\) lifts \(q\). The second
comparison gives \((v+m)-(u+w)\in K_r\). The sum is \(b-a\) by the last column and row. This proves
\eqref{sum}.

In particular \(K_{mq}=K_q\) for \(m>0\).

\subsection{One quotient coordinate}\label{one}

Fix \(q\ne0\) in \(Q\) and put \(K=K_q\). We first realize the monoid of pairs \((x,m)\) with \(\rho
x=mq\) and \(m\in\mathbb N\). We call \(m\) the rank. Our object of rank one will have a decreasing
sequence of direct summands whose successive complements belong to \(\mathcal D\). We must choose
these complements so as to realize all the differences in \(K\).

By Section~\ref{relations}, for every \(d\in K\) and every rank-one \(x\) we have \[x=t+u=t+v,\qquad
u-v=d,\qquad u,v\in I.\] The pair can be chosen with any prescribed finite number \(N\) of copies of
each available in a single segment of the sequence of summands. Repeat the preceding extraction \(2N\)
times on successive rank-one remainders. For two pairs of the same difference, refine
\(u_1+v_2=u_2+v_1\) in \(I\). This gives \(u_i=u'+c_i\), \(v_i=v'+c_i\) for a common pair of the same
difference. Iterate finitely. Use the \(u\)-decompositions on the first \(N\) extractions and the
\(v\)-decompositions on the last \(N\). Thus \(x=x'+N(u+v)+w\) with \(x'\) rank one and \(w\in I\).
This argument does not produce or require a fixed infinitely repeatable pair.

Starting at an arbitrary lift of \(q\), we build \(x_0=x_1+l_1\), \(x_1=x_2+l_2\), and so on, with
\(l_i\in I\). The layers \(L_i\) in \(\mathcal D\) have classes \(l_i\). At each step we may append
arbitrary extra finite segments obtained by the preceding extractions. By also shrinking the rank-one
remainder for one enumerated element per step, every element of positive rank \(m\) is eventually
\(mx_n+a\), \(a\in I\). At any fixed \(n\), two such expressions coincide exactly when their offsets
differ by an element of \(K\), by \(K_{mq}=K_q\) and Section~\ref{relations}. In making the sequence
cofinal, a finite reserve retained in \(x_n\) will be taken out at the next step. Thus the remainder
below a prescribed lift occurs at latest one step after that lift is considered.

\subsection{Operators on successive summands}\label{moving}

Enumerate \(k\) without repetitions as \(c_1,c_2,\ldots\) and choose \(d_i\in K\) generating \(K\)
(zeros allowed). Write \(W_n=\bigoplus_{j\le n} L_j\). We construct row- and column-finite matrices on
the formal sum of layers, giving an operator \(T\) for which \(T-c_i\) has a normalized inverse
\(S_i\) modulo finite-support matrices. Its actual split kernel and cokernel will be supported on a
finite prefix, of difference \(d_i\).

Inductively \(T_n\) on \(W_n\) has, at \(i\le n\), a normalized inverse for \(T_n-c_i\) with specified
kernel and cokernel projections each split into a fixed and a moving part. Fixed projections are
unchanged from the step of introduction and their class difference is \(d_i\). Moving projections are
supported entirely on \(L_n\) (on rows and columns), with classes \(U_i,V_i\) of difference \(-d_i\).
We use object names also for their classes. A reserve of \(n+1\) copies of each \(U_i,V_i\) per index
has already been extracted from the tail for the next layer. More precisely \(x_n=r_n+\sum_{i\le
n}(n+1)(U_i+V_i)\) with \(r_n\) rank one. The start has empty prefix.

At the next step put \(h=n+1\). Use all the reserves in \(L_h\). From \(r_n\) extract pairs
\(U'_i,V'_i\) of difference \(-d_i\) for \(i\le h\), with \(2h+4\) copies of each available. Put aside
\(h+1\) copies for the following reserve in \(x_h\). Use the other \(h+3\) copies and extraction
remainders in \(L_h\), also taking the scheduled extra segment from the remaining rank-one element.
This precisely defines \(x_n=x_h+l_h\).

First form a base object \(Z\) from \(W_n\) and one fresh summand \(P_i=U'_i\oplus V'_i\) per \(i\le
h\). On it use \(T_*=T_n\oplus\lambda 1\) with \(\lambda\) outside the tested set. We specify separate
changes \(\Delta_i\) of \(T_*-c_i\).

\begin{itemize}\renewcommand{\labelitemi}{$\bullet$}
\tightlist
\item
 For \(i\le n\), replace the zero map from the old moving kernel \(U_i\) to the old moving cokernel
\(V_i\), together with the scalar block on \(P_i\), by a block with kernel \(U'_i\) and cokernel
\(V'_i\) in \(P_i\). Use the isomorphism \(U_i\oplus V'_i\cong V_i\oplus U'_i\), which exists by
cancellativity. All other blocks stay as before in the domain and codomain splittings for this test.
\item
 For \(i=h\), split the defects of \(T_n-c_h\) arbitrarily and keep them fixed. They have equal class
by cancellativity. Zero the shifted block on \(P_h\). Designate \(V'_h\) as additional fixed kernel
and \(U'_h\) as additional fixed cokernel, leaving \(U'_h,V'_h\) as moving kernel and cokernel.
\end{itemize}

For each \(i\) the change factors as \(A_i B_i\) through \(D_i=U_i\oplus P_i\) (omit \(U_i\) for
\(i=h\)), using the domain projection. Its range lies in \(V_i\oplus P_i\) with the analogous
omission. Put \(D=\bigoplus D_i\) and take \(h\) copies as auxiliary blocks. These fit by the explicit
counts above. Apply Lemma~\ref{schur} to $F_i=T_*-c_i+\Delta_i$, writing $H_i=H-c_i$ as in the lemma.
Use the resulting operator as $T_h$, with scalar $\lambda$ on any unused summands. By
\eqref{projection} the new moving projections remain supported on the new layer. For persistence we
maintain two more invariants. Write \(E_j,G_j\) for the moving kernel and cokernel projections
respectively and \(S_{i,n}\) for the current normalized inverse.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
 Every moving kernel projection is orthogonal to every fixed kernel projection, even for different
tests. The analogous assertion holds for cokernels.
\item
 \(E_j S_{i,n}\) kills inputs from \(W_{n-1}\), and \(S_{i,n}G_j\) has zero output into \(W_{n-1}\),
for all \(i,j\le n\).
\end{enumerate}

The first ensures \(C\) kills old fixed kernels and old fixed cokernel projections kill \(R\), so the
shears leave the old fixed projections exactly unchanged. It renews itself since on the base the new
moving projections are on \(P_j\) disjoint from all fixed ones, including those just introduced (the
two choices on \(P_h\) are complementary on each side). In the displayed projection formulas products
across tests still vanish whenever the corresponding base products vanish.

For old tests choose $F_i^{-}$ to retain $S_{i,n}$ on the unchanged complement, invert the new
isomorphism on $V_i\oplus U'_i$, act by the inverse shifted scalar on unrelated fresh slots and vanish
on the designated cokernel. For the second invariant the upper left block of the new inverse is
exactly \(F_i^{-}\), the indicated normalized inverse. On \(W_n\) inputs this has no output into
\(P_j\) for \(j\ne i\), and its output is killed by the base moving kernel projection at \(i\).
Likewise the base moving cokernel at \(j\) has zero output through \(F_i^{-}\) into \(W_n\) for \(j\ne
i\), and is killed by \(F_i^{-}\) for \(j=i\). The projection formulas now give the second invariant
at \(h\).

Consequently \(T_h\) and the inverses of all previously tested shifts agree with their previous values
on all rows and columns of \(W_{n-1}\). For \(T_h\) this follows from support. For the inverse the
upper left block \(F_i^{-}\) on old inputs and outputs differs from the old inverse only through the
moving defects and fresh summands. On inputs from \(W_{n-1}\) it equals the old inverse with no fresh
output, and likewise for output rows. The new lower left block \(-H_i^{-1}CF_i^{-}\) therefore
vanishes on these inputs by the second invariant, and the upper right block \(-F_i^{-}RH_i^{-1}\)
vanishes on these output rows for the same reason. This proves stabilization, including the absence of
later new entries in those rows and columns.

In particular, to compute any specified finite list of rows and columns of \(T\) and of the \(S_i\),
one may stop at a stage at which those positions lie in \(W_{n-1}\) and all the indicated scalars have
been introduced. This fact will allow us to change the remaining summands in Section~\ref{trans}.

The resulting row- and column-finite limits obey the normalized inverse identities with precisely the
fixed defects, since the moving projections escape each prefix and each product entry stabilizes. This
proves the claimed operator construction.

\subsection{The category and its monoid}\label{tail}

Adjoin \(X\) represented by the formal sum of layers, with mixed arrows to and from old objects of
finite support. Its endomorphisms are pairs of a symbol in \(k(t)\) and a row- and column-finite
matrix reducing modulo finite support to that symbol evaluated at \(T\). This evaluation exists by
factorization over \(k\) and the inverses just constructed. The symbol is retained even if the matrix
quotient is zero. Products use matrix products and the evident symbols. Take finite sums and split
idempotents. The old category remains full. The finite-support ideal has every finite list supported
in a finite old corner. Hence Section~\ref{idx} gives regularity.

Let \(X_n\) be \(X\) with the first \(n\) layers removed. Every class with positive symbol rank \(m\)
is \(mX_n+A\) for some \(n\) and old \(A\). Indeed diagonalize the symbol idempotent by elementary
matrices, adjusting determinant with a diagonal commuting with the diagonalized idempotent. Elementary
changes lift invertibly. Cut off a prefix containing all finite corrections and old summands. Rank
zero gives precisely old objects. Increasing \(n\) appends the corresponding \(m\) copies of the
intervening layers to \(A\).

By Section~\ref{idx}, the index of a morphism of $mX_n$ invertible in symbols belongs to
$\operatorname{Gr}I$. Extending by identities on removed prefixes therefore gives the same index
calculation as on \(mX\). Elementary symbol matrices have index zero, and \(t-c_i\) has index \(d_i\).
Thus all indices lie in \(K\) and every element of \(K\) occurs already for \(m=1\) on every tail, by
compressing lifts of products and inverses.

An isomorphism \(mX_n+A\cong mX_n+B\) yields a top block of kernel \(H\) and cokernel \(J\) with
\(H+A\cong J+B\) by eliminating the invertible image block. Hence \([B]-[A]\in K\). Conversely, if
this difference belongs to \(K\), choose a top block with that index and use cancellativity in \(I\)
to obtain \(H+A\cong J+B\). Combining it with the image block gives the desired isomorphism. The
assignment \(mX_n+A\mapsto mx_n+[A]\) now gives the claimed monoid isomorphism, using a common prefix
for sums and comparisons.

\subsection{Several quotient coordinates}\label{many}

Let \(q_1,\ldots,q_r\) be the nonzero basis images of a simplicial stage. Use
Sections~\ref{one}--\ref{tail} on each axis over the same \(\mathcal D\). Between distinct new
generators take only finite-support matrices through old layer objects. The symbol fields of distinct
generators are orthogonal. Regularity and cutting idempotents work as before. The index of a
symbol-invertible matrix is the sum of indices on its diagonal symbol blocks, since cross blocks are
finite. Every sum of indices on the occupied axes is attainable. Thus the monoid is canonically
\begin{equation}\label{pull}
P(q_1,\ldots,q_r)=\{(x,m)\in M\times\mathbb N^r:\rho x=\textstyle\sum_j m_jq_j\}.
\end{equation}
 Indeed any \(x\) of this rank splits into the prescribed pieces plus ideal terms. On each occupied
axis choose a deep common tail for the finitely many pieces. Two expressions on the same resulting
tails are equal in \(M\) exactly when the offsets differ by \(K_{\sum_j m_jq_j}\). By \eqref{sum} this
is exactly the criterion from the block indices and cancellativity in \(I\). If no axis is occupied
this is equality in the full old category.

Given \(m\) distinct prescribed scalar tests and labels in \(K_q\), process these simultaneously as
the first layer from the zero prefix. For each label \(d_i\) extract a pair \(U_i,V_i\) of difference
\(-d_i\). Start with a generic scalar operator on \(P_i=U_i+V_i\). At test \(i\) zero just the shifted
map on \(P_i\), designating fixed kernel \(V_i\) and fixed cokernel \(U_i\), with the opposite moving
pair. Use the same Schur construction for the \(m\) corrections. Shear transport keeps the fixed
classes exactly \(V_i,U_i\). There are no accidental old defects. The two invariants hold because the
initial old space is zero and the base projections are disjoint on each side. Continue by introducing
one scalar at a time, indexing the number of copies by the total number of tests rather than by the
layer number. At a late cut with \(s\) tests there are \(s+1\) reserves for each moving pair.
Normalized inverses use the previous inverse on every unchanged block.

Given a preliminary lift \(y\) and an integer \(H\), extract \(2m+2+H\) copies of both terms per pair
using successive remainders. Of these leave \(H\) copies of each outside the chosen top \(x\), so
\(y=x+B\) with \(B\) exactly this sum. Inside \(x\) use \(1+m\) copies for the base and auxiliary
slots, and \(m+1\) for the next reserve. Extraction leftovers can be used as scalar blocks. For no
requests use the ordinary start. Cutting a pre-existing operator to obtain external copies could
create unwanted defects. In the cofinality schedule of Section~\ref{moving} a shrinkage of the
rank-one remainder may leave a reserve in the current tail. That reserve is consumed at the very next
step, so cofinality still holds.

\subsection{Passing between simplicial stages}\label{trans}

Let \(q_v=\sum_j A_{jv}q'_j\) give a transition, with \(A\) nonnegative integral. The desired map on
\eqref{pull} is \((x,m)\mapsto(x,Am)\). We lift any finite diagram of true equations in the built
source stage to a suitably initialized next stage. The old category is kept fixed.

\textbf{Finite requirements.} Use words on old objects, tops and all named tails. Include the latter
because lower removals need not be replaceable by positive additions. Work with the following
presentation on tops and old objects. Include all old morphisms, layer injections and projections with
their orthogonality and contraction equations, the operator \(T\) on each top and the normalized
inverses \(S_i\). Include the row and column actions on individual layers, and the two inverse
equations up to the fixed defect projections. Every such expression is finite by row and column
finiteness. Impose also the normalized zero actions. Tails are named splittings of the complementary
finite-prefix projections.

These relations suffice. Products through finitely many layers form an ideal by the action equations.
Modulo it the presentation is the orthogonal collection of symbol fields by ordinary polynomial
localization, since each \(T-c_i\) becomes invertible and the actual symbols give the reverse map. A
zero-symbol term therefore reduces by a finite derivation to a finite matrix. Its vanishing is tested
by entries in the old category. Mixed maps and cross maps have just the finite matrices. Formally
adjoining the specified splittings gives the corner presentation because any expression can be
sandwiched by the relevant split maps. Thus finitely many equations require only finitely many such
relations.

Fix the finite list of relations first. For each source top choose a cut after \(n\) layers
so that all shifts on this list have been introduced and every layer, tail prefix, fixed defect,
input and output required by the list lies in \(W_{n-1}\). Retain all \(s\) tests introduced
by the cut. For the additional tests the fixed defects may lie in the last layer.
The finite prefix \(T_n\) and its normalized inverses agree with the limit on
the tested rows and columns. This follows from the one-layer delay in Section~\ref{moving}. Write
\(U_i,V_i\) for the moving defects at that cut. The remaining monoid class is
\[x_n=r_n+(s+1)\sum_i(U_i+V_i).\] The remainder \(r_n\) maps to \(q_v\) in \(Q\). Use \(H=\max_v s\)
for the extra summands below.

\textbf{Target tests.} Split each \(r_n\) into the prescribed occurrences \(e\) of the target axes
plus an ideal offset by Section~\ref{relations}. For all occurrences of each target axis choose a
common preliminary lower lift \(y_j\), transferring the remainders to the offsets. By \eqref{sum}, for
each test \(c_i\) at \(v\) write \[ d_i=\sum_{e\text{ from }v} d_{e,i},\qquad d_{e,i}\in
K_{q'_{j(e)}}.\] Choose shifts \(\lambda_e\in k\) so that at each target axis all the requests
\(c_i-\lambda_e\) are distinct. Only finitely many scalars are excluded successively. Initialize that
axis with those requests and labels \(d_{e,i}\), using Section~\ref{many} with \(H\) external copies.
Replace every occurrence of \(y_j\) by its actual top and its sum of extra summands. The originally
chosen offsets and reserves are still present.

On each occurrence use \(T'_j+\lambda_e\) as the preliminary operator. At test \(c_i\) the sums of
resulting fixed kernel and cokernel objects over occurrences are denoted by \(H_i,J_i\), respectively.
They have difference \(d_i\). For each request \((e,i)\) the external summand \(B_{j(e)}\)
contains \(H\) copies of the corresponding fixed kernel object, up to the shear isomorphism.
Distinct requests on the same axis use distinct tests. Summing over occurrences therefore
provides \(H\ge s\) disjoint copies of each \(H_i\) outside the new tops, simultaneously for
all \(i\).

\textbf{Last correction.} Use as base the old \(W_n\) carrying \(T_n\) and the new occurrences
carrying the translated operators. At test \(i\) leave the old fixed defects alone. Replace the zero
map from moving and new kernels to moving and new cokernels by an isomorphism \[U_i+H_i\ \cong\
V_i+J_i.\] This holds because the differences are \(-d_i\) and \(d_i\), and \(I\) is cancellative. The
correction factors through \(U_i+H_i\) using the domain projection. Its range lies in \(V_i+J_i\).
Lemma~\ref{schur} now needs \(s\) copies of the sum of all these factor objects. These copies are
provided by the reserves in the source and the extra summands set aside in the target. Use a scalar
outside the tests on everything unused.

The Schur complements now have precisely the old fixed defects. Orthogonality across tests leaves
their projections unchanged by the shears. On \(W_{n-1}\) the old tested rows and columns of \(T_n\)
are untouched since the moving projections live on \(L_n\). For the normalized inverses their base
actions on these inputs and outputs are unchanged because the modification uses just the moving
defects and the new objects. The auxiliary output on old inputs vanishes by \(E_j
S_{i,n}|_{W_{n-1}}=0\) for all \(j\), and the opposite row vanishes by the dual invariant of
Section~\ref{moving}. This verifies every action and inverse equation used in the proofs.

Transport all assigned arrows on a top through a single isomorphism to a chosen word of its required
class. For each named source tail in the proofs use the actual complement of its prefix in the
displayed construction. Its class is correct by the decomposition of \(r_n\) and the intermediate
layers. No prefix is cancelled in \(M\). Transport this complement independently to the chosen tail
word. For other word generators choose any representatives supplied by \eqref{pull}. This proves the
finite lifting assertion.

\subsection{Proof of Theorem B}\label{endext}

Choose a simplicial sequence for \(Q\) by countability and the dimension group theorem \cite{EHS}.
Delete coordinates mapping to zero, projecting subsequent incidence matrices accordingly. Conicality
ensures such coordinates map only to deleted coordinates, and the limit does not change. The limit of
\eqref{pull} along \((x,m)\mapsto(x,Am)\) is \(M\). Indeed every quotient element occurs, and two
occurrences of the same \(x\) eventually have the same vector. A stage with no coordinates simply uses
\(\mathcal D\).

The substitutions just constructed lift finite diagrams, fix the given category $\mathcal D$ and
induce the required maps on \eqref{pull}. Use both variants of Lemma~\ref{diagonal}. Since all classes
in $I$ have representatives in $\mathcal D$, this realizes $I$ as the prescribed full subcategory up
to equivalence.

\subsection{A stably finite wild example}\label{example}

Put \(I=\{0\}\cup(\mathbb Q_{>0}\times\mathbb Z)\) with componentwise addition. Take \[M=I\ \sqcup\
(\mathbb N[1/3]_{>0}\times\mathbb Q_{>0}).\] Write elements of the second part as pairs (rank, weight)
and add them componentwise. An ideal element \((a,z)\) adds weight \(a\) and leaves rank unchanged.
The integer disappears in a mixed sum. The quotient is \(\mathbb N[1/3]\). The ideal is a dimension
monoid. The group \(\mathbb Q\times\mathbb Z\) ordered strictly by first coordinate is unperforated
and interpolates by choosing an intermediate rational coordinate, or using the forced common element
if extreme coordinates tie.

To refine an equality of positive total rank, remove zero margins, refine the ranks over a common
power of three and give every cell the positive rational weight equal to its row weight times its
column weight divided by the total weight. For zero-rank cells give each ideal row its required
integer in one positive-rank column and each ideal column its required integer in one positive-rank
row. Put zero in other integer slots. The two sets of requirements are disjoint, and the positive-rank
margins discard integer data. Rank-zero equalities refine in \(I\).

Weight detects stable finiteness. Adding a positive-rank element identifies \((1,0)\) and \((1,1)\) of
\(I\), so cancellation fails. By \cite[Theorem 2.14]{AG} this is wild. Each \(K_q\), \(q>0\), equals
\(0\times\mathbb Z\). Inside any fixed element the number of copies of any fixed nonzero ideal element
is bounded by the ratio of weights. Thus a construction using arbitrarily many copies of one fixed
nonzero pair would fail here. This example has order units. More precisely the positive-rank element
of rank and weight one is an order unit, by taking a sufficiently large multiple strictly larger in
both coordinates.

\section{Isomorphism in a fixed fibre of V}\label{graphs}
We use elements of infinite prime height as in \cite[Section 6]{KS}. We need control of the extra
vertices contributed by an arbitrary base field.

\subsection{Coding over arbitrary constants}
For a countable field $F$ fix distinct primes $\ell,q,r$ different from its characteristic. For a
countable simple graph $L$ put
\[
 K_L=F\big(x_i^{1/\ell^n},(1+x_i)^{1/q^n},
 (1+x_i x_j)^{1/r^n}\mid i\in L,\ \{i,j\}\in E(L),\ n\ge0\big),
\]
including isolated vertices in the first two families. Use independent variables and coherent roots,
taking roots of units with constant coefficient one in formal power series at zero by successive
comparison of homogeneous parts. Finite stages embed in iterated Laurent series in fractional
variables. Variable permutations act on power series before passing to fractions, giving compatible
maps for induced embeddings.

Call a nonzero element $s$-high if it has an $s^n$-th root for every $n$. On any field of the same
characteristic form the graph $\Gamma$ with vertices $z$ that are $\ell$-high with $1+z$ $q$-high,
excluding $p$-th powers in characteristic $p>0$. Join distinct vertices $z,w$ when $1+zw$ is $r$-high.
\begin{lemma}
$\Gamma(K_L)=\Gamma(F)\sqcup L$, with $i$ represented by $x_i$.
\end{lemma}
\begin{proof}
$F$ is relatively algebraically closed by successive Laurent valuations. In one variable a nonzero
algebraic element has valuation zero, and subtracting its constant term would give an algebraic
element of positive valuation over the coefficient field. Roots of elements supported on a finite
variable set may be tested within that set. Take residues successively in the extra variables. A root
of a nonzero element independent of the last variable has valuation zero. Its residue belongs to the
smaller tower since all coefficients of the generators in the last fractional variable belong there,
including those of mixed edge roots by expansion at zero.

Work on finitely many variables over $k=\overline F$, with rational field $B=k(x_i)$. The tower is
abelian Galois over $B$ since all relevant roots of unity are present. Suppose $z$ is $s$-high and
lies in a finite radical stage $P$. For $\sigma$ over $B$ and $y^{s^n}=z$, the ratio $\sigma(y)/y$
lies in $P$. Indeed each automorphism fixing $P$ multiplies $y$ by a constant root of unity and
commutes with $\sigma$. Thus $\sigma(z)/z$ has roots of every such order in $P$ and belongs to $k$, by
taking divisor orders on a normal projective model of $P$ over $k$. Applying this to $z$ and $1+z$,
linear independence of $1,z$ for nonconstant $z$ forces both multipliers to be one. Hence $z\in B$.

For an $s$-high rational function the order at any irreducible polynomial outside the $s$-family of
radicands is zero. Indeed the $s$-power roots there are roots of units and give unramified extensions.
The other radical extensions have degrees and ramification indices prime to $s$ by Galois theory.
Taking orders of arbitrarily deep roots proves the assertion. Consequently
\[
 z=a\prod x_i^{m_i},\qquad 1+z=b\prod(1+x_i)^{n_i}.
\]
Neither expression can have a pole since their possible affine pole divisors are disjoint. Set
$x_j=-1$ for $n_j>0$. This forces all $m_i$ for $i\ne j$ to vanish. The sole root of $1+a x_j^{m_j}$
is $-1$, so $a=1$ and $m_j=1$ or a power of the positive characteristic. The tower is separable over
$B$, hence $x_j$ has no $p$-th root and only exponent one survives the vertex test. Irreducibility of
$1+x_i x_j$ gives the edge test by the same order argument. No $1+c x_i$ with $c\in F^\times$ can pass
that test. Relative algebraic closure handles all constant tests.
\end{proof}

\subsection{Division coefficients}
Let $D$ be a countable division ring with centre $F$. For finitely many central variables $X$, $D[X]$
has a division ring of fractions $D(X)$. For two nonzero polynomials of degrees at most $d$, their
right multiples by polynomials of degree at most $n$ give two subspaces of dimension
$\binom{n+|X|}{|X|}$ in degree at most $n+d$. They intersect nontrivially for large $n$. The left
argument is identical. In iterated Laurent series an element commuting with $D$ has central
coefficients. If such an element $z$ satisfies $zQ=P$ for polynomials with $Q\ne0$, apply an
$F$-linear functional on coefficients nonzero on some coefficient of $Q$. This gives $z\in F(X)$.

For any finite radical stage $K$ on $X$ the ring $D(X)\otimes_{F(X)} K$ is simple with centre $K$. In
a nonzero ideal take a shortest nonzero tensor sum with independent second factors and normalize the
first coefficient to one. Commutators with $D(X)$ have shorter length and vanish, forcing every
coefficient to be central. This gives a unit and also proves the centre assertion. The map to the
Laurent division ring in fractional variables is therefore injective. A domain finite dimensional on
both sides over $D(X)$ is a division ring by injectivity of multiplication. Taking the union gives a
countable division ring $D_L$ with centre $K_L$, since a central element must already commute with its
own stage. All maps are compatible on the specified generators and inverses.

\subsection{Substitution and recognition}\label{recogn}
In case (i) use Section~\ref{ideal} over $\overline{\mathbb Q}$ with the ideal $J$ of finite elements.
In (ii) use Theorem B with an ultramatricial realization of $J=I$ over the same field, taking instead
$J=M$ and a direct ultramatricial realization if $I=0$. In these cases put $D=F=\overline{\mathbb Q}$.

In (iii) pass to a countable regular category realizing $M$. Start with representatives of every
class, include witnesses to every valid isomorphism of finite sums and close iteratively under
additive category operations, inner inverses and splittings inside the given category, including
identifications of new objects with their representatives. No false isomorphisms are introduced. For
an atom $d$ represented by $P$, $D=\operatorname{End}(P)$ is a division ring since every nonzero
endomorphism has nonzero split image and coimage. Refining a decomposition of $nd$ against its $n$
atomic terms shows that every summand is a multiple of $d$. Thus the full subcategory on the ideal $J$
generated by $d$ is equivalent to finite dimensional right $D$-spaces.

In each case substitute the same diagram of finite tuples of vector spaces with coefficients extended
from $D$ to $D_L$, using Proposition~\ref{subst}. Its map on $V$ is the identity by the simplicial
presentation. The original generating list still generates. Use its finite-support ring, or the
endomorphism ring at a fixed order unit. The centre of the endomorphism ring of each nonzero object in
the substituted ideal has all residue fields isomorphic to $K_L$. Indeed its endomorphism ring is a
unital limit of finite products of matrix rings over $D_L$. Delete factors killed in the limit. A
central element then comes from a central tuple at some stage, so satisfies a polynomial split over
the global central scalars $K_L$. This proves the assertion in each residue field.

For each old nonzero class whose generated ideal meets $J$ trivially choose one residue field of the
centre of its endomorphism ring. This ring is unchanged by substitution, since any arrow in either
direction to $J$ has zero split image. Consider the countable list of connected components of
$\Gamma(F)$ and of the graphs of the chosen residue fields of the same characteristic.

For an input graph $G$ on $\mathbb N$, attach infinitely many private leaves to every vertex and a
root adjacent to all original vertices. At the root attach one separate pendant path of $n$ new
vertices for each $n$ in a fixed infinite $S\subseteq\{2,3,\ldots\}$. In the connected graph $L(G)$
the root is the unique vertex of infinite degree without a leaf neighbour. The other vertices of
infinite degree induce $G$, and the finite components after root deletion recover $S$. Choose $S$
avoiding every marker read this way from the countable list. Then $K_{L(G)}$ recovers $G$ and cannot
be any of the excluded fields.

A Morita equivalence induces an additive equivalence on finitely generated projectives. If the
transported ideal meets the new designated ideal nontrivially, take a nonzero object in the
intersection and a residue field of its endomorphism centre to recover both graphs. Otherwise its
nonzero objects have the unchanged endomorphism rings just considered, which contradicts the marker
choice.

\subsection{Uniformity}\label{borel}
Graph isomorphisms extend to isomorphisms of the marked constructions. Induced embeddings extend by
matching the leaves and paths, and induce functors by the substitution presentation. They preserve the
marked $V$ and are faithful since a nonzero arrow has nonzero split image. The countable random graph
therefore gives the asserted host. For Borel uniformity fix tables for the countably many finite
labelled radical stages, their division rings and inclusion maps. Equality in the union is tested on
finite supports. Equality in the additive presentation is existence of a finite derivation, a
countable union of Borel tests. Take least representatives and form matrices. Conversely the category
of finite matrix idempotents with corner morphisms admits a Borel choice of skeleton by least
representatives. Equivalence is isomorphism of these additive skeletons, and countable structures code
into graphs. This proves cases (i)--(iii) of Theorem D.

\subsection{An extension to increasing unions}\label{more}
\begin{proposition}
The conclusion of Theorem D also holds if a countable regular realization contains a nonzero finitely
generated projective $P$ whose endomorphism ring is a unital increasing union of semisimple artinian
rings.
\end{proposition}
\begin{proof}
Pass to a sequence by countability. If some prime multiple of the identity is not invertible, its
kernel is a nonzero central summand by regularity, and we replace $P$ by this summand. Its corner is
again such a union by starting at a stage containing the projection. Otherwise the ring contains
$\mathbb Q$. In either case all stage blocks have the same characteristic after adjoining the prime
field (in characteristic zero each prime multiple is already invertible at every stage since its
kernel cannot survive). Write $k$ for this prime field.

Apply the preceding division construction block by block to the stages of $A=\operatorname{End}(P)$,
with the same variables. We detail compatibility since a transition need not preserve centres. A
unital map $D\to M_t(D')$ extends into $M_t(D'_L)$ by formal series. On any finite support the image
of a nonzero series from $D_L$ has invertible leading coefficient, hence is invertible over the
Laurent division ring in matrix size $t$. Inductively its entries belong to $D'_L$ since rational
operations suffice and a square matrix over a division subring invertible over a larger division ring
already has full rank over the subring. General block maps reduce to these by splitting the images of
the diagonal matrix units, identifying their ranges by the other matrix units and conjugating.
Coefficientwise expansion proves compatibility with composition and independence of these choices.
Nonzero multiplicities are unchanged. The union $A_L$ is regular and $V(A)\to V(A_L)$ is an
isomorphism by the finite stage descriptions. Substitute on the full category of summands of finite
sums of $P$ by extension of scalars. This is precisely the category on the ideal generated by $[P]$.

Consider any nonzero object in this ideal. Its endomorphism ring before substitution is a union
$B=\bigcup B_i$ of the same kind, using a matrix corner from the first stage containing its
idempotent. Taking this corner commutes with the extension by diagonalization at each stage. Put
$H_i=B_i\cap Z(B)$. This is a regular subring of the finite product $Z(B_i)$, since the group inverse
of a central element computed in $B_i$ is still central in $B$ by splitting its central support in
$B$. Indeed for central $a$ and $aba=a$, $ab$ is the identity on the ideal $aB$ and is central, and
the inverse there is unique. Hence $H_i$ is a finite product of fields, by splitting its finitely many
idempotents.

We claim that the extended centre is the union of the extensions of the $H_i$ by the same radical
field construction. Centrality of these extensions follows coefficientwise. Conversely a central
element at extended stage $i$ has every Laurent coefficient in $H_i$, by commuting with all later
original stages. On a field factor $h$ of $H_i$ choose one supporting block of centre $F$. Its
coordinate $z$ belongs to $K_L(F)$, where the base is shown explicitly. It belongs to $K_L(h)$ as
well. Write
\[
 z\sum c_j e_j=\sum d_j e_j
\]
with $e_j$ a finite $k$-independent list in $K_L(k)$, $c_j,d_j\in F$ and nonzero denominator. Such a
list stays independent after extending constants by coefficient comparison. Comparing coefficients
gives a linear system over $h$ with finitely many columns, hence with the same kernel dimension after
extension to $F$ by selecting a row basis. A nonzero solution over $h$ has nonzero denominator by
independence. The other blocks supporting $h$ give the same expression since the coefficients agree
under the embeddings of $h$. This proves the claim. In particular central idempotents are unchanged
and at each point $x$ of their Stone space the residue field becomes $K_L(F_x)$ for the original
residue field $F_x$, by taking the union along the selected factors.

Finally the marker must avoid the graphs of possibly uncountably many $F_x$. Enumerate the original
centre. Equality of two names in $F_x$ is clopen in $x$ by the support idempotent of their difference.
All graph tests are thus Borel by countable quantification. For each named vertex read the set of
sizes at least two of finite path components attached at that vertex after its deletion in its
connected component. This is Borel by finite path tests and countable quantification. For each name
only countably many values have nonmeagre inverse image, since disjoint nonmeagre Borel sets are
comeagre on distinct basic open sets. Exclude those values for every name and every object, together
with the earlier countable exclusions for disjoint objects. With the resulting marker, on a comeagre
set of each Stone space the base graph has no component of the marked form. For a common nonzero
object in the intersection of the two ideals the isomorphism of centres induces a homeomorphism of
nonempty Stone spaces. By Baire choose a point good on both sides. Its residue fields recover the
graphs as before. In the disjoint case one good point suffices against the single excluded residue
field of the unchanged corner. All stage tables are countable, so the uniformity argument applies
unchanged.
\end{proof}

\section{Exact lifts in selected tame presentations}\label{exact}

We prove the remaining cases of Theorem D. For this purpose a lift must be compatible with embeddings
of the graph fields. The finite choices in Section~\ref{diag} depend on the equations being tested. We
give a different construction for the following presentations.

\begin{theorem}\label{pure}
Suppose a nonzero monoid is a sequential limit of finitely generated conical refinement monoids with
zero-reflecting arrows. Assume that for each nonminimal free point of each stage the image of its mark
has only free maximal points in its support. Then the conclusion of Theorem D holds.
\end{theorem}

The condition permits regular points below a free maximum. The proof occupies the next three
subsections. It imposes no requirement on the image of a minimal free point.

\subsection{Coefficient fields and rows}
In this section we start over $\mathbb Q$ and take $k_i$ to be successive purely transcendental
extensions by finitely many new independent parameters at each step. For a graph $L$ use at step $i$
the field $K_i=K_L(k_i)$ in the notation of Section~\ref{graphs}. Equivalently, adjoin the same
independent parameters to $K_L(\mathbb Q)$. All numerical choices of labels, decompositions, and
isomorphisms of lower words will first be made over the $k_i$ and then transported to $K_i$.

We record the changes needed in Section~\ref{adj} over a field $K$ which need not be algebraically
closed. All active labels are $K$-rational. For each monic irreducible $f$ of degree greater than one,
$f(T)$ is an actual isomorphism. On principal parts this follows from local nilpotence of $T-c$ and
$f(c)\ne0$, and on $O_c$ and $K(t)$ it follows by multiplication. Include these inverses in the
presentation and their actions on columns and rows. Polynomial localization gives the same symbol
field and the additional factors have zero index. The proof of the monoid calculation is unchanged.

On $K(t)$ use for rows the span of
\[
           w\longmapsto \mathrm{Res}_b(wr\,dt),
           \qquad b\in K,\quad r\in K(t),
\]
and on $P_c,O_c$ take restrictions. These rows separate vectors by Laurent coefficients. They are
stable under multiplication on the argument by rational functions and projection to principal parts,
whenever these operations are composed on the full space before restriction. In fact, if $\pi_c$
denotes principal part at $c$, then
\[
 \mathrm{Res}_c((\pi_c w)r\,dt)
     =\mathrm{Res}_c(w(r-\pi_c r)\,dt).
\]
For $b\ne c$ only finitely many Taylor coefficients at $b$ of $\pi_c w$ are needed. The coefficient of
degree $j$ is
$(-1)^j\mathrm{Res}_c(w(t)(b-t)^{-j-1}dt)$, as is checked on $(t-c)^{-m}$. These formulas include the
action of the normalized inverses, by division after removing the constant term on $O_c$ where
necessary. Finite perfectly paired subspaces suffice for every finite cut in Section~\ref{adj}. For
fresh copies in the placement argument one can always use unused bilateral sectors.

The row maps are well defined under extensions of $K$. Indeed, if a sum of residues at distinct points
vanishes on the full space, testing polynomials with arbitrary finite jets at these points shows that
each coefficient $r_b$ is regular at its point. Testing $(t-b)^{-m}$ for $m\ge1$ then shows that
$r_b=0$. On a summand $P_c$ or $O_c$ first compose with its projection on the full space and use the
preceding formulas. Hence every linear relation among rows persists. Translations of the variable
transport rows by translation of the rational functions and their points. This proves functoriality of
the stage presentations over field embeddings fixing the active data. At a graph adjunction the same
assertion follows directly from the universal localization and the presentation of
Proposition~\ref{subst}. These maps preserve the word classes and are faithful by splitting the image
of a nonzero morphism.

\subsection{Translating the free operators}
Make the retract enlargements of Section~\ref{regprime}. The retractions and sections preserve
supports and the hypothesis of Theorem~\ref{pure}. All lower generators at a nonminimal free point
occur in an absorbed lower word by the positive kernel argument. Their images are therefore supported
strictly below the free maxima of its image.

Use the notation of Section~\ref{free}, now testing all active labels of the source mark. For each
occurrence $e$ of a maximal free mark in the image word choose its own new transcendental $b_e$. On
that occurrence put $T_{w(e)}+b_e$. At the point
\[
                        \beta_{e,c}=c-b_e
\]
install the label $n_{e,c}$ given by \eqref{lower} and Section~\ref{free}. Do this for all source
points before defining any arrows. All the $\beta_{e,c}$ requested at a target mark are distinct.
Choose its positive kernel labels at additional rational points avoiding the requests. For occurrence
$e$ every active point other than its own requests has translated value transcendental over the source
field, by independence of the $b_e$. On a remaining lower summand of the image word take a fresh
transcendental scalar. A minimal free source has no sectors and endomorphism field $K_i(t)$, so it can
be sent to a fresh scalar on its entire image, regardless of the support.

For a nonminimal source write $H_c,J_c$ for the two defect words of the translated operator at $c$,
and $A_c,B_c$ for the images of the source defects. In the lower group
\[
                     [H_c]-[J_c]=[A_c]-[B_c].
\]
The translated principal and local sectors at the designated points are exactly $P_c\otimes H_c$ and
$O_c\otimes J_c$ in the translated variable. The notation denotes a finite list of sectors after
grouping the coefficient words. To check this, translation takes the Laurent basis at $\beta_{e,c}$ to
that at $c$ and the local ring to the corresponding local ring. All other active sectors give
invertible factors for this test.

Choose $S$ with $H_c+B_c+S\cong J_c+A_c+S$, and put $Q=B_c+S$, $D=J_c+S$. Then
\[
                H_c+Q\cong A_c+D,\qquad J_c+Q\cong B_c+D.
\]
Every letter of $Q$ occurs strictly below some maximal free occurrence, so one can allocate a fresh
bilateral sector for each letter, using different sectors for different tests. The decomposition
$K(t)=P_c\oplus O_c$ splits multiplication by $t$ into the two sector operators except for the single
map taking the coefficient of $(t-c)^{-1}$ to the constant term. Delete this map on $Q$. Use the two
displayed coefficient isomorphisms to regroup the principal and local sectors. Restore the single map
on $D$. This leaves precisely the desired defects on $A_c,B_c$ and an invertible bilateral sector on
$D$ at the test $c$.

Here the regrouping is a description of operators on the sector spaces. No infinite change of basis is
required as a morphism of the target category. The coefficient isomorphisms commute with the scalar
actions on equal types of sectors. Thus the only changes to the translated operator are the deleted
and restored maps, each a finite sum of columns times lower arrows times rows. The residue identities
above put them in the finite ideal, also when the source and range use different occurrences.

On each of the resulting $A_c,B_c$ sectors send source vectors and covectors by extension of
coefficients in the translated variable, transporting through the indicated coefficient isomorphisms.
Assign each source bilateral sector a disjoint list of unused bilateral sectors for its image word,
letter by letter. There are countably many available for each lower generator. The contraction
equations hold by the residue formulas and disjointness. On the used sectors the operators give the
prescribed actions. On unused sectors every source polynomial coprime to the active linear factors
acts invertibly. Translated active values there are transcendental or are other designated source
values at which the polynomial is nonzero. The same holds on the restored bilateral sectors. More
explicitly, on the original blocks the inverse of such a polynomial in the translated operator is
present by localization. On each modified block the sectorwise inverse differs from this inverse by a
finite map, by the identity $U^{-1}-V^{-1}=U^{-1}(V-U)V^{-1}$ and stability of the vector and row
spaces. For an active shift let $U,V$ be the modified and original shifted operators and $S,R$
their respective normalized inverses on the sectors. There we have
\[
 S-R=S(1-VR)+S(V-U)R+(SU-1)R.
\]
The defects $1-VR$ and $SU-1$ and the difference $V-U$ are finite maps. Since $S$ preserves
columns and $R$ preserves rows, each term on the right is finite. Thus the indicated operators
and normalized inverses are actual arrows in the target category. All relations of Section~\ref{diag}, including the
extra polynomial inverse relations, are satisfied at once.

At regular points use Section~\ref{regular} with a fresh transcendental scaling factor. The
polynomials to be avoided have coefficients in the source field and nonzero constant term. The lower
identifications do not enter the diagonal determinants. Thus this gives a functor on the entire stage.
The coefficient isomorphisms needed in these constructions can be chosen over the target parameter
field $k_{i+1}$ because the stage monoid calculation is valid there. All these choices are
consequently independent of $L$. This proves that the stage functors commute with induced embeddings
of graphs. They are faithful since the monoid maps reflect zero.

\subsection{Centres in the limit}
We give the centre argument explicitly. At a single stage the endomorphism ring of a word with just
one maximal support point has no nontrivial central idempotent. Otherwise its two nonzero
complementary summands would have no common nonzero summand even after taking multiples. One of them
still contains the maximal point in its support and generates the order ideal of the word, a
contradiction. Here the order ideal of a word consists of the words on its support, by the complement
argument of Section~\ref{finite} and by taking enough multiples for the free multiplicities. The
centre of a regular unital ring is regular. A central element $a$ with $aba=a$ generates the ideal
with central identity $ab=ba$, and is invertible there. Thus the centre in question is a field.

At a regular maximum kill the lower ideal. The graph presentation becomes that of the upper graph with
ports deleted. Indeed the port objects become zero, and each localization relation specializes to the
relation on the remaining vertices, with the reverse inclusion of the required inverse relations
obtained by adjoining identity blocks. The centre injects into the centre of this nonzero quotient.
Each upper vertex has two different real loops $a,b$ by positivity of the presentation matrix. For a
central vertex endomorphism $z$, both $a^n z$ and $b^n z$ are rational real path series for large $n$.
This follows by cancelling ghost prefixes in the finite ghost times rational expression of
\cite[Proposition 2.5 and Section 4]{AB}, using the convention of Section~\ref{regprime}. The rational
path algebra embeds in the formal path algebra and in the regular algebra. A series commuting with $a$
is supported on powers of $a$. In each homogeneous degree compare multiplication on the two sides by a
higher power of $a$. The same holds for $b$. In
\[
                    b^n(a^n z)=(b^n z)a^n
\]
the only common path is $b^n a^n$. Thus $za^n=a^n z=\lambda a^n$, and the ghost right inverse gives
$z=\lambda$. The vertex is full in the upper graph by positivity, so all nonzero full corners have the
same scalar centre.

For a nonminimal free mark, let $z$ be central with symbol $h(t)$. On a bilateral sector untouched by
the finite correction it acts by multiplication by $h(t)$. It commutes with the projection onto the
constant vector along a functional taking value one on that vector. Applying this identity to the
constant vector shows that $h(t)$ is scalar. The symbol map is injective on the centre by the field
assertion. Every word with just this maximum has the same centre as the mark by Morita equivalence
inside their common generated subcategory. A minimal free mark has endomorphism field $K_i(t)$.

Now a central element of a limit corner is represented at a finite stage and commutes there with every
endomorphism of its representative, by faithfulness. Use the transfer relations to absorb each
nonmaximal letter into a comparable maximal one, then group the remaining letters by maximum. Its
restrictions are scalar except possibly on minimal free letters, and all these restrictions become
scalar on their respective blocks at the next step by the chosen specializations. Hence the element
satisfies a polynomial split over $\bigcup_i K_i$. Every residue field of every nonzero corner centre
is therefore this union. Adjoining independent transcendentals to $K_L(\mathbb Q)$ does not change
$\Gamma$. A high rational function has zero order at every affine prime in those variables and hence
is constant in them. Rational field extension also adds no roots of constants.

Taking the finite-support ring on a fixed generating list, or the endomorphism ring at a chosen order
unit, now proves Theorem~\ref{pure} by the marker argument of Section~\ref{recogn}. Countable stage
tables on finite graph supports suffice for Borel coding, since all field elements and all expressions
in the presentations use finitely many vertices. Equality in the limit is witnessed at a finite stage.

\subsection{Three sources of presentations}
We check the hypotheses in reverse order for cases (vi), (v), and (iv) of Theorem D.

If $M$ is tame and $2x\le x$ implies $x=0$, a zero-reflecting presentation cannot contain any regular
point. This gives the first application.

For a regular monoid, meaning $2x\le x$ for every $x$, use the tameness of regular conical refinement
monoids \cite[Introduction]{AP}. At each finite stage change every free point to a regular one with
group $H_p=\mathbb Z\oplus G_p$, putting incoming transfers in the second coordinate and retaining the
group maps on completions. This is the universal map of that stage to a regular commutative monoid.
Indeed in a semilattice of groups the letters of a given point land in one group by mutual domination
by multiples. They extend uniquely to its group completion. For comparable points the lower group
identity acts trivially on the upper group image, by the addition relation on positive letters. The
transfer identities thus extend to differences as well. This gives the universal property.
Consequently the new sequence has the same limit. The old maps to $M$ extend, and the two composites
are identities by generation under addition and group inverses. The new stage arrows reflect zero
since a nonempty support is generated by positive letters with nonzero images and the external zero is
a separate group. This proves the regular case.

Finally let $M$ be countable and primely generated. We use the finite factorization in the proof of
\cite[Theorem 4.6]{AP}. For a finite set of letters of its $I$-system the submonoid they generate
factors into a finite system and back to $M$, with composite inclusion. In the notation of that proof
the first map retains the specified letters at their original points. The returning map on $I'$ is the
inclusion of letters, and the additional points $J'$ of Lemma 4.5 are minimal free points with trivial
group, sent to single nonzero letters strictly below each of their prescribed upper points. At each
step include among the next finite data the images of a generating list of the preceding stage, as
individual letters, together with the letters of the next enumerated element of $M$. Compose the
return map with the next factorization map. The resulting arrows reflect zero and equalize at the next
stage all equalities valid in $M$. Their limit is $M$. Every nonminimal free mark stays at its
original free point. The additional minimal marks are unrestricted in Theorem~\ref{pure}. This
completes the proof of Theorem D.

\section{Primitive extensions with prescribed rational ranks}\label{rational}

This section proves Theorem E independently of the realization theorems. We use only the field
construction and the marker of Section~\ref{graphs}. Throughout, $T$ is a nonzero countable unital
regular algebra over a countable field $k$, and $M=V(T)$. All algebra maps between unital algebras in
this section preserve the identity.

For a regular ring the image of a rectangular matrix is a finitely generated projective. We use
\emph{rank} for the value on that image of an additive nonnegative function on $V$ normalized at the
unit. It is faithful if positive on all nonzero classes.

The monoid $S(M)$ in Theorem E has refinement. After deleting zero margins, let the rational row and
column sums be $q_i,r_j$, of common total $s$. Give cell $(i,j)$ first coordinate $q_i r_j/s$ and
second coordinate the corresponding entry of any refinement in $M$. The strict positivity of all these
numbers is useful. Every nonzero element dominates $(d,0)$ for all sufficiently small $d>0$, and
$(d,0)$ generates the least nonzero order ideal. The first coordinate detects zero and proves stable
finiteness. Projection to the second coordinate is the quotient by this ideal, since rational offsets
can equalize the first coordinates.

\subsection{Finite compressions}\label{compress}

Represent $T$ faithfully and unitally by row- and column-finite matrices on a countably infinite basis
over $k$, as in \cite[Section 3]{Go}. Here is one construction. Take countably many copies of the left
regular module and a countable-dimensional separating subspace of its algebraic dual stable under the
transposes of all the operators, obtained by closing the coordinate functionals under these
transposes. Exhaust this dual pair by nested finite perfectly paired subspaces, at each step working
on the two orthogonal complements of the preceding pair. Dual bases of the successive pairs give
biorthogonal bases on both sides. The action and the transpose action then give the two finiteness
assertions.

Enumerate the operators as $a_1,a_2,\ldots$. Choose increasing finite sets $F_n$ exhausting the basis
indices, containing the first $n$ indices, and containing the supports of the images of $F_{n-1}$
under $a_i$ and its transpose for $i\le n$. Put $F_l=\varnothing$ for $l\le0$. For $a\in T$ write
$a[n]$ for compression to $F_n$.

For each $m\ge1$ form a finite matrix model of size $d_m$ by taking copies of the blocks $F_n$, $1\le
n\le m$, so that block type $n$ occupies the fraction
\[
             \frac{2^{-n}}{1-2^{-m}}
\]
of the total dimension. Clear denominators, including the block sizes. Write $L_a$ for the direct sum
of the $a[n]$ in this model. Write $e_j$ for the coordinate projection onto $F_n\setminus F_{n-j}$ in
each copy of block $n$. We use $\rho$ for ordinary matrix rank divided by $d_m$, also on rectangular
matrices of blocks of size $d_m$. Thus the identity in matrix size $l$ has rank $l$.

The following statements hold in every model. The assignment $a\mapsto L_a$ is unital and $k$-linear.
The projections $e_j$ increase and
\begin{equation}\label{mass}
 \rho(1-e_j)\le 2^{1-j}.
\end{equation}
For each $a,b,j$ there is $h$, independent of the model, with
\begin{equation}\label{support1}
L_a e_j=e_h L_a e_j,\qquad e_j L_a=e_j L_a e_h,
\end{equation}
\begin{equation}\label{support2}
L_aL_b-L_{ab}=e_h(L_aL_b-L_{ab})e_h.
\end{equation}
Indeed, for $a=a_i$ and $h\ge i+j$ the inner coordinates $F_{n-h}$ map into $F_{n-j}$ under
both $a$ and its transpose. Indeed, for $n\le h$ the inner set is empty. Otherwise $n-j\ge i$
and $F_{n-h}\subseteq F_{n-j-1}$, so the defining condition for $F_{n-j}$ applies. For the product defect, on all sufficiently late blocks the first
operation on $F_{n-1}$ stays inside $F_n$, and the same holds for the transposed product in reverse
order. Enlarging $h$ covers all earlier blocks.

For $a\ne0$ and each fixed $j$,
\begin{equation}\label{detect}
 \liminf_{m\to\infty}\rho((1-e_j)L_a(1-e_j))>0.
\end{equation}
Choose a single $n$ with both indices of a nonzero entry in $F_{n-j}$. Its contribution is at least
$2^{-n}/|F_n|$ from model $n$ onwards. The argument works also for $L_a-\lambda 1$ after extension to
any field $K\supset k$, unless $a=\lambda1$ as an operator over $K$.

\subsection{Making the ranks rational}\label{freeze}

For each countable graph $L$ let $K_L$ be the field of Section~\ref{graphs} with $F=k$. An induced
embedding of graphs acts on coefficients by the indicated field embedding. We first construct the
ambient algebras in which the compressions will be used.

\begin{lemma}\label{ambient}
For every such $L$ there is a countable unital regular $K_L$-algebra $C_L$ with a faithful rational
rank on all finite matrices. Two idempotents, possibly of different sizes, are equivalent exactly when
their ranks agree. The elements $L_a,e_j$ satisfy \eqref{mass}--\eqref{support2} and the positivity
conclusion of \eqref{detect}, including its scalar variant. Every rational number in $[0,\rho(e_j)]$
occurs as the rank of an idempotent under $e_j$, and
\[
                    Z(e_j C_L e_j)=K_L e_j \qquad(j\ge1).
\]
The construction is Borel on countable graph codes and respects induced embeddings, preserving all the
indicated elements and ranks.
\end{lemma}

\begin{proof}
We describe the choices simultaneously for all graphs. At any finite step we have a sequence of matrix
models, with the same sizes and block multiplicities for all coefficient fields. A named element has a
matrix value in each model. Initially the names are the compressions, the coordinate projections and
the scalars. At later steps the values of old names are always carried along by block sum. A
rectangular matrix is transported by the same block sum on its domain and range, with the evident
reordering of the coordinates.

\smallskip
\noindent\emph{One rank requirement.}
To fix the normalized rank of a given expression, pass to a subsequence on which the ranks $r_m$
converge to $l$. A constant subsequence suffices if one exists. Otherwise take a term with value $a\ne
l$ and choose a rational $q$ strictly between $a$ and $l$, sufficiently close to $l$. For all
sufficiently late $m$,
\[
 q=\theta_m a+(1-\theta_m)r_m,\qquad
 \theta_m=\frac{q-r_m}{a-r_m}\in\mathbb Q,\qquad
 0<\theta_m<\varepsilon_s ,
\]
where $s$ counts the rank requirements and $\varepsilon_s=2^{-s-3}$ for $s\ge1$. Replace model $m$ by
copies of itself and of the chosen model in these dimension proportions. This fixes the rank exactly
at $q$. Earlier fixed ranks are unchanged because they have the same value in every model still in
use. Every equation already true in all models remains true. If all $r_m$ are positive the chosen rank
is positive, even when $l=0$.

Each such step reduces any positive lower limit of ranks by at most a factor $1-\varepsilon_s$. Taking
subsequences or sums of pairs whose two indices tend to infinity preserves lower limits as lower
bounds. Since $\prod_s(1-\varepsilon_s)>0$, each test in \eqref{detect} still has a positive lower
bound when its rank is fixed. Here the equations \eqref{support1} and \eqref{support2} are exact even
in the early model used in a mixture. Merely asymptotic equations would not justify this operation.

\smallskip
\noindent\emph{Names and witnesses.}
Use ring expressions in the names, matrices of these expressions, and the following operations for
adding fresh names. First fix the ranks of any finite list needed for a request, including the
differences of the two sides of each tested equation. A fixed rank zero is exact equality on every
current model.
\begin{enumerate}
\item For each matrix add an inner inverse, using Gaussian elimination with the first available pivots.
\item For each pair of idempotents of equal fixed rank add rectangular equivalence witnesses. Use
ordered bases of the two images, identifying them by their basis vectors and extending by zero on the
two kernels.
\item For $q\in\mathbb Q\cap[0,\rho(e_j)]$ amplify all models as necessary to clear its denominator
and select the first $q d$ coordinate positions in the range of $e_j$ in a model of current size $d$.
\item For each expression $z=e_j z e_j$, decide whether to retain a scalar equality or a witness to
noncentrality as follows. If infinitely many restrictions to the range of $e_j$ are nonscalar, pass to
those models. Otherwise pass to scalar restrictions. If one scalar occurs infinitely often, retain
that subsequence and its equality. In the remaining case pair successive models with distinct scalars
by direct sum. The restrictions are now nonscalar in every model. In either nonscalar case choose the
first matrix unit in the corner not commuting with the restriction. Fix the rank of the commutator
immediately. It is positive by the preceding argument.
\end{enumerate}

We specify how these operations give a single schedule independent of the input graph. A request is
made over a finite labelled graph $H$, with a finite list of expressions and scalar parameters in
$K_H$. The new names are indexed by the request and a copy of $H$ in the input graph, that is, an
induced embedding of its labelled vertices. On a given copy use the images of the chosen matrices. If
an expression involves names belonging to several copies, the request is made on their finite union
with the full induced graph and with all the specified inclusions. Include vertices used by scalar
parameters as well. There are countably many such requests. At each step perform the selected
subsequence, amplifications and mixtures for \emph{all} graphs, even those with no copy of $H$. All
operations on a copy commute with extension of fields, since ranks, zero tests and the ordered pivot
choices do. Later mixtures transport each witness block by block. They do not recompute the witness.
Distinct presentations of a request may introduce distinct witnesses, which is harmless.

Enumerate the requests fairly, for example by listing finite expressions at each step of birth and
visiting successive finite initial segments of the lists. Include the rank of every rectangular
matrix, and process every conditional request after fixing its prerequisite ranks. A failed
prerequisite then remains false. If a scalar equality is retained in step (4), its scalar belongs to
$K_H$ and the equality is transported on every copy. This countable schedule requires no choice
depending on an infinite input graph.

\smallskip
\noindent\emph{Passage to the algebra.}
For each graph take all expressions modulo equality in every model from some step onwards.
Equivalently, two expressions are identified when the fixed rank of their difference is zero. Every
finite calculation can be performed at a common step. The matrix rank identities and inequalities pass
to the resulting algebra, as do the equations for the witnesses. In particular the rank is faithful
and the algebra regular. The corner tests prove the centre assertion, since every corner element is
represented by a compressed expression. The scalar map is injective by the rank of the identity.

For clarity about measurability, fix the tables for the countably many finite graph fields and all
their labelled inclusions, and the outcomes of the schedule on them. Expressions on a graph have
finite supports. Their availability and equality are determined by these tables on the union of their
supports. Taking least representatives gives Borel countable algebra codes. The same description gives
injective maps for induced graph embeddings, by faithfulness of the preserved rank.
\end{proof}

\subsection{The ideal and the quotient}\label{idealrank}
Put $C=C_L$ and set
\[
 J=\bigcup_{j\ge1}e_jCe_j,\qquad
 A=\{L_a+x:a\in T,\ x\in J\}.
\]
It follows from \eqref{support1}--\eqref{support2} that $A$ is a unital $k$-algebra, $J$ is a
two-sided ideal in $A$, and $a\mapsto L_a+J$ is a homomorphism onto $A/J$. By \eqref{detect} it is
injective. In particular the quotient identification is independent of the graph. The ideal $J$ need
not be an ideal of the ambient algebra $C$. Its ideal property is used only in $A$.

The ideal $J$ is regular with local units. For idempotents in matrices over $J$, equality of ranks
gives equivalence in $C$. Sandwiching the witnesses by the idempotents puts them in matrices over $J$.
Conversely equivalence preserves rank. By \eqref{mass} and Lemma~\ref{ambient}, sums of subprojections
of the $e_j$ realize all nonnegative rational ranks. Hence $V(J)=\mathbb Q_{\ge0}$. In particular $J$
is simple, since any nonzero idempotent generates every other one up to finite sums and summands.
Every nonzero $x\in A$ satisfies $xe_j\ne0$ for large $j$, as otherwise $\rho(x)\le\rho(1-e_j)$. Thus
$J$ is essential and is the unique least nonzero ideal.

For $x\in A$ lift an inner inverse modulo $J$ to $y\in A$. Then $d=x-xyx\in J$. Choose $z\in J$ with
$dzd=d$. The element $y+(1-yx)z(1-xy)$ is an inner inverse of $x$. This also works for rectangular
maps between idempotent summands, with the corresponding identities on the two sides. The ring $A$ is
also dense in $C$ for the rank metric since $e_jce_j\in J$ and $\rho(c-e_jce_j)\le2\rho(1-e_j)$ for
$c\in C$.

The ring $A$ is primitive. Indeed for a nonzero idempotent $e\in J$ take a simple quotient of $eA$ by
a maximal proper submodule. The image of $e$ survives and is fixed by $e$, so the annihilator cannot
contain $J$. It must be zero.

For $z\in Z(A)$ each $e_jze_j$ is scalar in its corner by Lemma~\ref{ambient}, with the same scalar
$\lambda\in K_L$ by nesting. Since $z$ commutes with the $e_j$, \eqref{mass} gives $z=\lambda1$ in
$C$. Writing $z=L_a+x$ with $x\in J$ and using the scalar version of \eqref{detect} shows that
$a=\lambda1$ over $k$, hence $\lambda\in k$. This proves $Z(A)=k$.

\subsection{Computing the entire monoid}\label{rankmon}
For an idempotent $p$ over $A$ write $\bar p$ for its quotient. Define
\[
 \Phi([p])=(\rho(p),[\bar p])\quad(p\ne0),\qquad \Phi(0)=0.
\]
It is additive. Suppose $p,q$ have equal rank and equivalent images. Lift the two inverse arrows in
the quotient to $x:p\to q$ and $y:q\to p$. Correct $y$ as above to an inner inverse $b$ and normalize
it by replacing it with $bxb$. Its image in the quotient is still the specified inverse. The residual
idempotents
\[
                       p-bx,\qquad q-xb
\]
belong to matrices over $J$ and have equal rank since $bx$ and $xb$ are equivalent. Their equivalence
in $J$ completes $x$ on the complementary summands to an isomorphism. This proves injectivity.

Given $(r,v)$ with $r>0$, lift a size $l$ idempotent of class $v$ to a matrix $a$ over $A$. With $E_j$
the sum of $l$ copies of $e_j$, put $x=(1-E_j)a$. It still lifts the given idempotent and $\rho(x)\le
l\rho(1-e_j)<r$ for large $j$. For any inner inverse $y$ of $x$, the idempotent $xy$ has rank
$\rho(x)$ and its image generates the same right module as $\bar x$. Append an idempotent over $J$ of
rank $r-\rho(x)$. This proves surjectivity and gives $\Phi([1])=(1,[T])$.

\subsection{Recognition and the common host}
Use $L=L(G)$ with the marker of Section~\ref{recogn} chosen to avoid the components of $\Gamma(k)$. A
Morita equivalence preserves the unique minimal nonzero ideal via the corresponding subcategory of
projectives. Every nonzero matrix corner on that ideal has centre isomorphic to $K_L$. Indeed its
idempotent belongs to a matrix ring over some $e_jCe_j$, and is full there by the rank comparison.
Centres are invariant under passage to full corners. Hence the equivalence recovers the field, and
thus $G$. In the other direction an isomorphism of graphs induces an isomorphism of the constructions.
Induced embeddings preserve both entries of $\Phi$ and act identically on the quotient $T$. The
algebra $A$ has a Borel enumeration by $L_a+e_jze_j$, with $z$ running through the expressions of
Lemma~\ref{ambient}. The countable random graph gives the common host. This proves Theorem E.

\subsection{One wild fibre with all countable regular quotients}\label{allrings}
\begin{corollary}\label{wildhost}
For each countable field $k$ there is a single countable pointed, atomless, stably finite wild
refinement monoid $W_k$ for which the family of Theorem E can be chosen so that every member has every
nonzero countable unital regular $k$-algebra as a unital quotient.
\end{corollary}
\begin{proof}
Consider congruences on closed $k$-algebra terms with countably many names and a unary operation $s$.
Impose the unital algebra identities, $0\ne1$, and $as(a)a=a$ on all terms. These are closed
conditions in a countable product of two-point spaces. On this compact zero-dimensional space take the
algebra $T_*$ of sections given by terms on finite clopen partitions, modulo pointwise equality. It is
countable and regular by using $s$ piecewise. Each desired algebra occurs by enumerating its elements
and choosing inner inverses. Evaluation is onto, and equality of terms is clopen.

Take $W_k=S(V(T_*))$. It is atomless by splitting off a smaller positive rational rank with zero
second coordinate. To see that $V(T_*)$ is noncancellative, take a countable unital regular
$k$-subalgebra of the endomorphism ring of a countably infinite dimensional space containing an
isomorphism between one and two copies of that space and its inverse, in matrix form. Start with their
entries and close successively under algebra operations and inner inverses, which exist by taking
complements of subspaces. At the corresponding point the finite inverse equations hold on a nonempty
clopen neighbourhood. Cutting the identity and the witnesses down to it gives $2x=x\ne0$ in $V(T_*)$.
Thus in $W_k$ the distinct classes $(1,x),(1,0)$ become equal on adding $(1,x)$. Stable finiteness was
proved above, so wildness follows from \cite[Theorem 2.12]{AG}. Composing the fixed quotient onto
$T_*$ with evaluations proves the assertion.
\end{proof}

\section{Universal central quotients}\label{quot}
All monoids in this section are conical. We use a compact space to parametrize the quotients. The
distinguished order unit specifies the central cuts in any realization.

\subsection{Evaluation}
Let $X$ be compact, metrizable and zero-dimensional. Suppose $P$ is a pointed refinement monoid of
sections of $(P_x,u_x)$ over $X$, closed under finite clopen pasting. Assume evaluation is onto at
every point, and sections equal at $x$ agree near $x$. Write $p_C$ for the unit section restricted to
a clopen $C$ and extended by zero.

\begin{lemma}\label{eval}
Evaluation at $x$ is the quotient by the order ideal generated by the $p_C$ with $x\notin C$. In any
unital regular realization $(V(R),[R])=(P,u)$ the classes $p_C$ are represented by a Boolean
homomorphism
\[
           \Cl(X)\longrightarrow \operatorname{Idem} Z(R),\qquad C\longmapsto e_C .
\]
For $J_x=\bigcup_{x\notin C}e_CR$ one has $(V(R/J_x),[R/J_x])\cong(P_x,u_x)$.
\end{lemma}
\begin{proof}
A section vanishing near $x$ is bounded by a multiple of the complementary unit. Sections equal near
$x$ become equal on adding to each the restriction of the other to the complement. Split $R_R$ into
projectives of classes $p_C,p_{X\setminus C}$. Cross homomorphisms vanish since a nonzero image would
be a common nonzero summand. Thus the projection is central. Central projections of the same class
coincide since an isomorphism of their right ideals preserves their central supports. Splitting along
the atoms of a finite partition proves the Boolean identities. The quotients by $e_CR$ are
complementary factors. Their directed limit is $R/J_x$. Idempotents and equivalences of idempotents
are given by finite matrix equations, so $V$ commutes with this limit.
\end{proof}
When zero sets of sections are clopen the same holds for the set of points where any fixed ring
element becomes zero. Use the class of its principal right ideal, which is generated by an idempotent.

\subsection{A universal tame monoid}
\begin{theorem}\label{tree}
There is a countable pointed tame monoid $P$ on the Cantor space with all nonzero countable pointed
tame refinement monoids as its evaluation quotients and no other evaluation quotients. The zero set of
each section is clopen.
\end{theorem}
\begin{proof}
Use a countable list of representatives of nonzero finitely generated pointed refinement monoids. Such
a list exists by the finite $I$-system description \cite{AP}. For each representative list all
order-unit preserving, zero-reflecting arrows to members of the list. There are countably many, and
identities allow repetition.

Start at $(\N,1)$. At a node with object $A$ and counter $j$ the left successor keeps $A$ by the
identity and increments $j$. The right successor uses arrow $j$ out of $A$ and resets the counter to
zero. At level $n$ take the finite product of the objects at that level. Send a coordinate to both
children by their assigned arrows. The direct limit $P$ is countable and tame, and the compatible
units give an order unit.

Evaluation at a branch is projection to the direct limit along it. Every branch class extends by zero
on the other nodes at a representing level. Equality at a branch holds at a finite level and hence on
a cylinder. Equality at all branches therefore holds at one common level by compactness. This
identifies the limit with a monoid of sections closed under clopen pasting. Zero reflection gives
clopen zero sets already at the representing level.

Take a sequential tame presentation, divide out at each stage the order ideal dying in the limit,
represent the given unit at some stage and propagate it forward. A sequence suffices by selecting
representatives of successive elements and equalizing successive finite lists of equalities valid in
the limit. Restrict each later stage to the order ideal of its propagated unit. An order ideal of a
finitely generated monoid is generated by the original generators lying in it, by heredity. The
restricted sequence exhausts the limit, because every inequality $x\le nu$ holds at a finite stage.
The initial arrow from $\N$ sends $1$ to the chosen unit. This sequence occurs on a branch by finite
delays. An infinite delay gives a constant tail.
\end{proof}

\begin{corollary}
Over any countable field a single countable unital regular algebra has as the pointed monoids of its
nonzero central quotients exactly the nonzero countable pointed tame refinement monoids.
\end{corollary}
\begin{proof}
To prove Theorem C, realize $P$ by Theorem A and apply Lemma~\ref{eval}. Conversely, for any order
ideal of a sequential tame limit divide each stage by the preimage of that ideal. The stage quotients
are finitely generated refinement monoids and the limit is the desired quotient since the defining
equalities with ideal offsets occur at finite stages. For a central quotient use the directed system
of complementary factors as in Lemma~\ref{eval}.
\end{proof}

\subsection{Varying both the monoid and the ring}
We now use the additional assertion in Section~\ref{ideal}, namely that in the tame realization over
$k=\overline{\mathbb Q}$ the full category on the ideal of finite elements can be chosen
ultramatricial. We also use the substitution result of Proposition~\ref{subst}. A finite element $d$
means one satisfying $d+a=d\Rightarrow a=0$.

\begin{theorem}\label{both}
One countable unital regular $k$-algebra $S$ suffices for the following two assertions.
\begin{enumerate}
\item Its nonzero central quotients realize exactly the nonzero countable pointed tame monoids.
\item Fix any such $(M,u)$ with a nonzero finite element. There is a Borel family of central quotients
$S_G$ of $S$, indexed by simple graphs on $\N$, with $(V(S_G),[S_G])\cong(M,u)$, such that
\[
 G\cong H\ \Longleftrightarrow\ S_G\cong S_H\
 \Longleftrightarrow\ S_G\ \text{and}\ S_H\ \text{are Morita equivalent}.
\]
All members embed into a common member preserving the marked monoid.
\end{enumerate}
\end{theorem}
\begin{proof}
First modify the tree of Theorem~\ref{tree}. Use finitely generated pointed objects marked with a
nonzero finite $d$ and require arrows to preserve the mark too. Start with a forest of two trees,
rooted at $(\N,1,1)$ and $(\N^2,(1,1),(1,0))$. Indeed one can arrange $0\ne d\le u$ by refining a
nonzero finite element below a multiple of $u$ and choosing a nonzero piece. If $d=u$ use the first
root. Otherwise choose a nonzero complement and use the second. Represent the decomposition $u=d+b$ at
a common stage in a zero-reflecting sequence. The representatives of $d$ remain finite since a nonzero
absorbed summand would survive to the limit. The construction therefore covers every desired marked
monoid. Write $P_*$ for its limit, $d_*$ for its mark and $B$ for the branch space. The element $d_*$
is finite by detection at finite stages.

Fix the category realizing $P_*$ as above. The full category on the order ideal $L$ generated by $d_*$
is ultramatricial, by restricting the simplicial presentation of the finite elements to classes
landing in $L$. For a graph $G$, finite or countably infinite, change the field on this subcategory to
$E_G$ by substitution as in Section~\ref{graphs}, using $E_G=K_G$ over $k$. Take the endomorphism ring
$A_G$ of the fixed unit object. Substitution does not change $P_*$. Inclusions of induced subgraphs
induce unital maps acting identically on $P_*$. They are injective, since the nonzero image of any
nonzero morphism splits and has nonzero class. The category presentation by finite paths and relations
gives
\[
                A_G=\underset{\longrightarrow}{\lim}_n A_{G|_{[n]}}
\]
with $[n]=\{0,\ldots,n-1\}$. Indeed each field element uses finitely many vertex and pair coordinates.
The ultramatricial subcategory over the enlarged field is generated under sums and summands by the
original objects, so the presentation on the unit corner uses only finitely many coefficients at a
time.

Form the countable unital regular algebra
\[
 A=\underset{\longrightarrow}{\lim}_n \prod_{H\ \mathrm{on}\ [n]} A_H
\]
using restriction of graphs and the inclusions just described. It is regular by the finite equation
for an inner inverse. Its monoid is the locally constant functions on graph space with values in
$P_*$, a tame monoid since finite products and sequential direct limits preserve tameness \cite{AG}.
Quotient at a graph by the complementary cylinder idempotents to obtain $A_G$. The image of
a clopen projection and its complement still have disjoint classes $p_C$ and $p_{B\setminus C}$
in the target. Both cross homomorphism groups therefore vanish as in Lemma~\ref{eval}.
The image is central, so uniqueness identifies it with the prescribed projection at each later stage.
It remains central in the limit. Consequently a further evaluation at $b\in B$ still yields a central quotient of $A$, say
$A_{G,b}$.

Fix $b$ representing $(M,u,d)$. The image of $L$ is the order ideal generated by $d$. Indeed any $z\le
nd$ lifts together with a complement at the branch. Their equality with $nd_*$ holds near the branch,
so cutting both lifts down to that neighbourhood gives lifts in $L$. For every nonzero object in this
ideal the endomorphism ring is still an ultramatricial corner over $E_G$. The quotient simply
restricts to the corresponding ideal quotient on this full subcategory. Equivalently, cut down by the
directed family of complementary central projections and take the limit. Each such quotient of an
ultramatricial algebra is ultramatricial, by taking the images of its finite matrix-product stages.
Every residue field of the centre of a nonzero unital such algebra is $E_G$. A central element lies in
a unital finite product of matrix algebras and commutes with it, so it satisfies a product of distinct
scalar linear factors. In a field quotient one factor vanishes, and scalars inject.

The chosen ideal need not be characteristic. If a Morita equivalence carries it to an ideal meeting
the second chosen ideal nontrivially, the centre of a nonzero object in the intersection recovers both
fields. Otherwise consider the countably many original representatives at $b$ of nonzero classes
disjoint from the ideal, meaning they have no common nonzero lower bound with $d$ or any multiple of
it. Their endomorphism rings at $b$ are unchanged by substitution. Indeed a representative $x$ may at
other branches have maps through $L$. Each such map vanishes at $b$ since its split image has class
below both the given class and an element of $L$. It therefore vanishes on a clopen neighbourhood of
$b$. Every substituted term through $L$ has original incoming and outgoing factors, and is killed by
such a cut. Original arrows inject after evaluation because the substitution preserves their image
classes. This proves the assertion even if no single neighbourhood works for all arrows.

Choose a residue field of the centre of each of these countably many nonzero original corners. Use the
connected graph $\widehat G=L(G)$ of Section~\ref{recogn}, choosing the marker to avoid the components
associated to the chosen fields and the base field. No $E_{\widehat G}$ occurs among the chosen
fields. Thus disjointness of the transported ideal would contradict the residue field assertion. The
choice is made once for the fixed $b$, without any assertion of Borel choice in $b$.

Set $S_G=A_{\widehat G,b}$. Graph isomorphisms induce isomorphisms of these quotients, and induced
embeddings remain faithful after evaluation by preservation of image classes. The countable random
graph gives the common host. Membership of an element of $A$ in the evaluation kernel is Borel in the
graph since it is killed on some cylinder about the graph after a clopen cut about $b$, a countable
union of cylinder tests. Taking least representatives gives Borel ring codes. Finally take $S$ to be
the product of $A$ and the unmarked algebra constructed from $P$ over $k$. Both factors are central
quotients and $V(S)$ is tame.
\end{proof}

\subsection{Extensions of dimension monoids}
To apply Theorem B uniformly we use a different parameter space. Start with names $0,u,a_i,b_i$ for
$i\in\mathbb N$ and a binary addition. Impose the identities of a commutative conical monoid, $u\ne0$,
and $a_i+b_i=u$. Add four quaternary operations giving a refinement of each equality $x_1+x_2=y_1+y_2$
and returning zero on other inputs. A diagram is a congruence on the closed terms together with the
specified predicates. Its relations are required on all terms. A section uses terms on finite clopen
partitions.

\begin{proposition}
Over any countable field a countable unital regular algebra realizes by central quotients every
nonzero countable pointed refinement monoid having an ideal and quotient both dimension monoids.
\end{proposition}
\begin{proof}
Add an ideal predicate on terms and require heredity, closure under addition, and membership of zero.
For each pair $a,b$ use a predicate $E(a,b)$ and functions $l,r$ with
\[
 E(a,b)\ \Rightarrow\ l,r\in I,\quad a+l=b+r .
\]
Require the converse for each choice of ideal offsets. Here $l,r$ are evaluated at $(a,b)$. Require
cancellation and unperforation in $I$ and modulo $E$. For the latter, unperforation means that
$E(nb,na+c)$ implies $E(b,a+d)$ for a chosen $d$. In $I$ require the analogous literal equality with
$d$ in $I$. All predicates respect the congruence.

For compactness with an order unit one needs bounds on the chosen witnesses. Refine $a+s=b+t$ with
$s,t\in I$. We get $a=z+u$, $b=z+v$ with $u,v\in I$. Thus one can take $l=v\le b$, $r=u\le a$.
Likewise if the class of $d$ is needed modulo $E$, refine $b+s=a+d+t$ and take the portion of the
$b$-row in the $d$-column. It is below $b$ and represents the same quotient class. Require these
bounds by naming complements, both also bounded. For the unperforation condition in $I$ the bound is
automatic. Use zero off the relevant conditions. These choices give a compact space with a uniformly
bounded evaluation for each term.

The sections everywhere in $I$ constitute an order ideal. Equality modulo this ideal is exactly
pointwise $E$, by the named offsets on a common partition. Every target with an order unit occurs by
naming all elements of its unit interval, their complements, and witnesses as above. The interval
generates by refinement against a finite sum of copies of the unit. The witness bounds and clopen
pasting ensure that the section monoid itself is pointed. Thus the ideal and quotient are cancellative
unperforated refinement monoids, hence dimension monoids by \cite{AG,EHS}. Apply Theorem B with an
ultramatricial realization of the ideal over the algebraic closure, then Lemma~\ref{eval} and
restriction of scalars.
\end{proof}

\begin{corollary}
One countable unital regular algebra suffices simultaneously for all the pointed monoids in
Theorem~\ref{tree} and the preceding proposition. For each of these monoids satisfying condition (i)
or (ii) of Theorem D, the reduction in Theorem~\ref{both} can be made among the central quotients of
this same algebra.
\end{corollary}
\begin{proof}
It remains to consider the extension diagrams with nonzero ideal. Use the algebra from the preceding
proposition over $\overline{\mathbb Q}$, with the full ultramatricial subcategory on the ideal of
sections everywhere in $I$. This ideal maps onto the entire designated ideal at each point. Indeed
membership of a term is a clopen condition, so extend the term by zero off the clopen where it
belongs. Repeat the finite graph product construction of Theorem~\ref{both} with this ideal and the
compact term space in place of the marked tree. The central projections commute with the maps for
induced graph embeddings by the same disjointness and uniqueness argument. On evaluation the image of the designated
ideal is exactly the prescribed nonzero ideal. The disjointness argument uses only this equality and
the fact that original morphisms whose image classes vanish at the point vanish on some neighbourhood.
Both properties hold here. The case $I=0$ is already covered by the tame construction, since a nonzero
dimension monoid has nonzero finite elements. Take the product with the algebra of Theorem~\ref{both}.
No assertion is needed that every quotient of this product remains in the union of the two classes.
\end{proof}

\section{A single stably finite test for realization}\label{test}
We now allow all countable conical refinement monoids. We first specify a universal pointed monoid
$U$, without assuming it has a regular realization. Then we replace it by a stably finite monoid with
a unique state.

\subsection{A single instance}
Take names $0,u,a_i,b_i$ for $i\in\N$, addition and four quaternary function symbols $r_{ij}$, $1\le
i,j\le2$. Let $\mathcal T$ be the set of closed terms. A point of $X$ is a congruence on $\mathcal T$
satisfying the following conditions on all closed terms.
\begin{enumerate}
\item Addition gives a conical commutative monoid with zero, $u\ne0$ and $a_i+b_i=u$.
\item On a quadruple $(x_1,x_2,y_1,y_2)$ with $x_1+x_2=y_1+y_2$ the four $r_{ij}$ have the given row
and column sums. Otherwise they are zero.
\end{enumerate}
A violation is detected on finitely many coordinates of $2^{\mathcal T\times\mathcal T}$, so $X$ is
closed. Every term is bounded by a fixed multiple of $u$ independently of the point, by induction
using the row bound. Define $U$ to consist of sections given by terms on finite clopen partitions,
identifying sections pointwise.

\begin{theorem}\label{universal}
$U$ is a countable pointed refinement monoid. Every nonzero countable pointed refinement monoid is an
evaluation quotient. The following are equivalent.
\begin{enumerate}
\item Every countable conical refinement monoid is $V(R)$ for a von Neumann regular ring with local units.
\item $U$ is $V(R)$ for such a ring.
\item A single countable unital regular ring with $(V(R),[R])\cong(U,u)$ realizes all nonzero
countable pointed refinement monoids by central quotients.
\end{enumerate}
\end{theorem}
\begin{proof}
There are countably many clopens by compactness and second countability. To refine an equality use the
four specified terms on a common partition. Equality of sections is clopen. Given $(M,v)$ enumerate
the interval $[0,v]$ by the $a_i$, allowing repetitions, choose complements $b_i$ and choose a
refinement for each valid quadruple. The names generate $M$ because every $x\le nv$ is a sum of $n$
elements below $v$, by refinement. Equality of term values gives the required point.

Condition (1) implies (2). Given the second, take the endomorphism ring of a projective of class $u$.
This projective generates under sums and summands. To make the realization countable, start with a
countable unital subring containing matrix entries representing every class. At each step adjoin inner
inverses for all current elements and matrices realizing all equivalences of current matrix
idempotents valid in the ambient ring. The union is regular and induces a bijection on $V$. Apply
Lemma~\ref{eval}.

Finally $M$ is an order ideal of the pointed refinement monoid $M\sqcup\{\infty\}$ obtained by making
$\infty$ absorbing. For an equality with infinite total choose an infinite row and column. Put
$\infty$ at their intersection, every other row sum in the chosen column and every other column sum in
the chosen row. All other entries are zero. The order ideal $M$ is realized by the corresponding ring
ideal. Indeed an idempotent with entries in the ideal generated by entries of the prescribed
idempotents factors through a finite sum of their projectives and hence is a summand. Regular ideals
have local units.
\end{proof}

\begin{proposition}
$U$ is nonseparative and therefore wild.
\end{proposition}
\begin{proof}
Start with $\{0,a,b\}$ with $2a=a+b=2b=b$ and $b\not\le a$. Use the embedding into a conical
refinement monoid given by \cite[the consequence of Theorem 1.8]{We}. It preserves the distinction
between $a$ and $b$. Close the two elements under addition and chosen refinements of all equalities in
countably many steps, then take the principal order ideal generated by $b$ in this countable
submonoid. The result is a countable pointed conical refinement monoid with the indicated failure of
separativity.

At its point of $X$ choose terms representing $a,b$. The equalities and the inequality $a\ne b$
persist on a clopen neighbourhood. Extend both terms by zero outside it. These sections violate
separativity in $U$. Tame monoids are separative by \cite[Theorem 2.3]{AG}.
\end{proof}

\subsection{A primitive realization problem with fixed ordered group}
Let $N=U\sqcup\{\infty\}$ with $\infty$ absorbing, and define
\[
                 \widehat U=S(N),\qquad \widehat u=(1,\infty).
\]
Here a state on a pointed monoid is an additive map into $\mathbb R_{\ge0}$ taking the order unit to
one. The rank on an idempotent over a unital regular ring is its value under the state, and the rank
on a matrix is the rank of its split image.

\begin{theorem}\label{last}
The following conditions are equivalent.
\begin{enumerate}
\item Every countable conical refinement monoid is realizable by a regular ring with local units.
\item $\widehat U$ is realizable by a regular ring with local units.
\item $(\widehat U,\widehat u)$ is realizable by a countable primitive stably finite unital regular
ring with a unique normalized rank, which is faithful, and with scaled ordered group
\[
              (K_0(R),K_0(R)^+,[R])\cong
                     (\mathbb Q,\mathbb Q_{\ge0},1).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
The verification of refinement at the start of Section~\ref{rational} applies to any refinement
monoid. Thus (1) implies (2). For (2) take the generating corner and the countable reduction of
Theorem~\ref{universal}. The classes $(q,0)$, together with zero, form the unique least nonzero order
ideal. The corresponding ideal of the ring is simple and essential, so the ring is primitive by the
cyclic module argument of Section~\ref{idealrank}. The first coordinate detects zero and gives stable
finiteness. For every $q,r>0$,
\[
              (q,x)+(r,\infty)=(q+r,\infty).
\]
In the group completion this identifies $(q,x)$ with $(q,\infty)$. The latter classes add as positive
rationals, and the first coordinate is a left inverse. This proves the assertion on the ordered group
and forces every state to be the first coordinate. This gives (3).

Finally the quotient by the least nonzero order ideal is $N$. The corresponding ring quotient realizes
$N$, and its ideal for $U$ realizes $U$. Here we use the elementary correspondence for regular rings.
The ideal generated by matrix entries of idempotents in an order ideal realizes exactly that order
ideal, and passage to the quotient gives the monoid quotient. Indeed idempotents lift by taking a
split image of a lift as in Section~\ref{rankmon}. Lifting an isomorphism of quotient projectives and
splitting the lift gives two residual summands in the ideal, hence equality after adding ideal terms.
The converse follows by applying the quotient. Now apply Theorem~\ref{universal}.
\end{proof}

\subsection{Scope}
The monoid $\widehat U$ is nonseparative, as is seen by giving the two witnesses in $U$ the same
positive rational coordinate. Realizing it would in particular answer the separativity question of
\cite[Question F]{ABCPV} negatively. Theorem E requires a regular realization of its quotient in
advance, so it leaves this existence problem open. A second question is whether Theorem D holds for
every nonzero countable realizable refinement monoid. In particular, Theorem~\ref{pure} requires a
restriction on free marks in a chosen presentation. The finite diagram argument of Theorem A supplies
no such restriction.

\end{document}